\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\usepackage{mathrsfs}

\hypersetup{pdftitle={The Half-Twist Formula for Deligne-Lusztig Varieties and a Counterexample on the Completed Braid Monoid},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries The Half-Twist Formula for Deligne--Lusztig Varieties and a Counterexample on the Completed Braid Monoid}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The positive braid lift of the longest Weyl group element is the half twist.
For a central longest element, Digne, Michel and Rouquier conjectured a translation involving the Ennola permutation on the completed positive braid monoid.
We prove the translation for pure equivariant kernels and determine degrees and weights for relative integral powers of the half twist with arbitrary irreducible unipotent coefficients.
For a word with fourteen open and eleven closed letters we compute both multiplicity polynomials and find an extra pair of adjacent degrees precisely over $\mathbb F_3$ in split types $B_n,C_n$ for $n\ge8$, $D_n$ for even $n\ge8$, and $E_8$.
\end{abstract}

\section{Introduction}

Deligne and Lusztig \cite{DL} constructed virtual characters
of finite reductive groups from the compactly supported
cohomology of varieties of flags. When the last flag is the
Frobenius image of the first, prescribing successive relative
positions gives a gallery. The braid relations preserve the
variety associated with a reduced segment. Allowing closures
of relative positions leads to the completed positive braid
monoid of Digne, Michel and Rouquier
\cite[\S2.1.2, p.~752]{DMR}. Its closed letters retain
information about the maps between strata of a flag variety.

The positive lift of the longest element is the half twist. Its square
is the full twist. The two translations proposed in
\cite[Conjectures~3.3.24 and~3.3.26, p.~785]{DMR} play different roles.
Bonnaf\'e, Dudas and Rouquier \cite{BDR} proved full-twist
translation by working in the quotient of the Hecke category
attached to a two-sided cell. In the half-twist problem,
centrality of the longest element allows one to use the
Ennola permutation of Brou\'e, Malle and Michel
\cite[Theorem~3.3]{BMM}. The weighted Euler identity of
\cite[Proposition~3.3.27]{DMR} then compares the two
alternating sums. Two adjacent cohomological degrees of the
same weight disappear from this comparison.

We use the cell estimates of Lusztig \cite{LusParameters}
and the analysis of the longest braid by Elias and Hogancamp
\cite{EHfull}. A weight bound for the half twist, combined
with the bound for its inverse, recovers the individual
degrees for pure kernels. For parabolic varieties we use
the ribbon category and induction in stages of Digne and
Michel \cite{DM,DM2006}. The full twist and the removal of
inner twists in type $A$ occur in Dudas's induction
\cite{DudasA}. Related results include the filtration and
relative full twists of \cite{ZConcentration}, the classical
degree formulas of \cite{ZDegrees,ZRepeated} and the
constant-coefficient trace calculation in
\cite[(87.1)--(87.3)]{BZ}.

For a gallery containing both open and closed letters the
differentials matter. The calculations in
\cite{ZGalleries,ZCuts} describe the effect of opposition on
type $A$ chains and the role of boundary maps. In particular,
\cite[Theorem~7.1 and Proposition~7.8]{ZGalleries} provide
a parameter complex, and \cite[Example~8.7]{ZGalleries}
exhibits a change of rank for a morphism. Here we need
a change in the differential obtained by deleting an actual
gallery step, with the induced change in cohomology.
We identify both geometric multiplicity functors on a split
Levi subgroup using morphisms in the Hecke category
\cite{BY,Soergel,EW,EWHodge} and rotation
\cite{EHcentral,GHW}. The Temperley--Lieb quotient
\cite{EliasTL}, Khovanov's arc algebra \cite{KhTangles}
and the twisted trace of \cite{BPW} reduce the question
to a two-component link of Mukherjee and Sch\"utz \cite{MS}.
Changing the planar closure gives a bound on the possible
ranks that can vary. Keeping four ends free gives the two
complete multiplicity polynomials.

Let $G$ be a connected
reductive group over $\overline{\mathbb F}_p$ and $F$ an isogeny such
that $F^\delta$ is a split Frobenius of cardinality $q^\delta$,
where $q>1$. Write $\Gamma=G^F$, $K=\overline{\mathbb Q}_\ell$
for $\ell\ne p$, $(W,S)$ for the Weyl system of a stable Borel
pair, and $\phi$ for the diagram action of $F$. For $I\subseteq S$
let $W_I$ be the standard parabolic subgroup, $w_I$ its longest
element and $\underline w$ the positive braid lift of $w$.
Write $w_0=w_S$, $\Delta=\underline{w_0}$ and $N=\ell(w_0)$,
using $\ell(\,\cdot\,)$ for the length function.
A unipotent irreducible is a constituent of some toral
Deligne--Lusztig character with trivial torus coefficient.
In a gallery the final flag equals the image of the first
under $F$. In a word $u$ an open letter $w\in W$
requires relative position $w$, and a closed letter $\bar w$
permits every position at most $w$ in Bruhat order.
Write $P_\xi(u)$ for the multiplicity polynomial
of $\xi$ in the compactly supported cohomology of this flag
gallery, with $h$ recording degree and $t$ recording half the
Frobenius weight. For central $w_0$ write $E$ for the unsigned
Ennola permutation, obtained from the substitution $q\mapsto -q$
on generic unipotent characters as in \cite[Theorem~3.3]{BMM}.
For a unipotent label $\xi$ let $a_\xi,A_\xi$ be the lowest and
highest powers in its generic degree. Put $D_\xi=2N_\xi-A_\xi$,
where $N_\xi$ is the number of positive roots in its own group.
For a unipotent $\rho$ of $\Gamma$ set
\[
 P'_\rho(u)=h^{-(2N-A_\rho)}t^{-N+(a_\rho+A_\rho)/2}
                      P_\rho(\Delta u).
\]

For a subset $I\subseteq S$ write
$\Delta_I=\underline{w_I}$ and $\Pi_I=\Delta^2\Delta_I^{-2}$.
A positive ribbon from $I$ to $\phi I$ is a product of
positive lifts of shortest parabolic double-coset
representatives taking each successive simple system to its
predecessor. Write $Y$ for its covering variety, $M$ for the
fixed points of the corresponding Levi endomorphism, and
$V_\mu$ for a simple $KM$-module, as in
Section~\ref{sec:prelim}. Put $k_\xi=D_\xi-a_\xi$. We call a mixed $G$-equivariant complex on pairs of flags
a pure kernel of weight $M_0$ if it and its Verdier dual
have weights at most $M_0$ and $-M_0$, respectively. In the normalization of
Section~\ref{sec:half-pure}, $D(\Delta)$ is the constant
sheaf on the open orbit extended by zero and shifted by
$[2N]$. Convolution $\odot$ integrates over the middle
flag and shifts by $[-N]$. Write $\mathcal H_\rho$ for the
graded multiplicity polynomial obtained by restriction to
the Frobenius graph and global sections.

\begin{theorem}\label{thm:main}
\leavevmode\begin{enumerate}[label=\textup{(\roman*)}]
\item
If $\mathcal K$ is pure of weight $M_0$, the $\rho$-part
of $D(\Delta)\odot\mathcal K$ on the graph in degree $i$
has weight $i+M_0+N-a_\rho$. If $w_0$ is central, then
\[
 \mathcal H_\rho(D(\Delta)\odot\mathcal K)=
 h^{N-A_\rho}t^{k_\rho/2}\mathcal H_{E(\rho)}(\mathcal K).
\]
In particular $P'_\rho(u)=P_{E(\rho)}(u)$ for products
of closed simple positions.
\item
Let a positive ribbon $\mathbf b:I\to\phi I$ satisfy
$(\mathbf b\phi)^d=\Pi_I^k\phi^d$, $\phi^d I=I$ for positive
integers $d,k$ with $m=2k/d$ integral. For any irreducible
unipotent $\mu$ of $M$, each constituent $\rho$ of
$H_c^*(Y,K)\otimes_{KM}V_\mu$ is unipotent and has
\[
 \text{degree }m(D_\rho-D_\mu),\qquad
 \text{weight }m(k_\rho-k_\mu).
\]
This assertion holds for every diagram action.
\item
Let $G$ be split semisimple of type $B_n,C_n$ for $n\ge8$,
$D_n$ for even $n\ge8$, or $E_8$. On the standard chain
of type $A_7$ specified in Corollary~\ref{cor:counter-highrank}
write the simple generators as $1,\ldots,7$ in order and put
\[
 u=(4\,5\,6)^4\,4\,5\,
 \bar3\,\bar4\,\bar5\,\bar6\,\bar7\,
 \bar2\,\bar3\,\bar4\,\bar1\,\bar2\,\bar3 .
\]
Let $\lambda=E(\rho)$ be the principal series character
labelled in classical types by the inflation of
$(2^4,1^{n-8})$ from the permutation group on the coordinates.
In type $E_8$ use the determinant times the unique
$50$-dimensional constituent of the permutation representation
on nonzero singular classes of the root lattice modulo two.
Then
\[
 \boxed{P_\lambda(u)-P'_\rho(u)
       =\mathbf 1_{\{q=3\}}(h^{27}+h^{28})t^{11}.}
\]
Here $\mathbf 1_{\{q=3\}}$ is one for $q=3$ and zero otherwise.
In particular \cite[Conjecture~3.3.26]{DMR} fails on the
completed monoid $\underline B^+$.
\item
In split semisimple groups with $w_0=-1$, consider words of
simple letters supported on products of type $A$ chains.
If only the exponents of a bounded number of open or closed
simple letters vary and the remaining length is bounded,
the set of prime powers at which translation can fail is
finite. The least such uniform exceptional set is computable,
even with no bound on the ambient rank.
\end{enumerate}
\end{theorem}

Section~\ref{sec:prelim} fixes the conventions and gives two
geometric constructions used in the proofs.
Section~\ref{sec:half-pure} proves the pure formula.
Section~\ref{sec:relative-half} treats integral powers,
then expresses the two sides on a product of type $A$
chains and gives the uniform bound for repetitions.
Sections~\ref{sec:recognition} and~\ref{sec:planar}
identify the functors and their maps on planar matchings.
Section~\ref{sec:counter} finds the two differing coefficients.
Section~\ref{sec:highrank} treats restriction to eight strands.
Section~\ref{sec:full-polys} gives the full difference and
evaluates the two polynomials. The appendix proves an
integral version of the marked reduction after inverting two.

\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:prelim}

\subsection{Geometric and representation-theoretic inputs}

We collect the facts used in the proofs, together with our
normalizations. All operations on sheaves are derived unless
the sheaf itself is specified. For a complex $A$ our convention
is $H^i(A[r])=H^{i+r}(A)$. A filtration of a complex means
successive distinguished triangles. Write $\mathcal B=G/B$
for the variety of Borel subgroups. The diagonal $G$-orbits
in $\mathcal B^2$ are indexed by relative position in $W$.
Bruhat order is the closure order on these orbits. Equivalently
$x\le y$ if a reduced expression for $y$ contains a reduced
expression for $x$ as a subword. A gallery of relative
positions is a sequence of flags with the prescribed positions
between successive terms and with last flag the image of the
first under $F$. Replacing an orbit by its closure gives a
closed position. Open and closed positions can be concatenated
in the completed monoid of \cite[\S2.1.2]{DMR}.

Fix a split power of Frobenius defined over $\mathbb F_Q$,
enlarging the field so that the correspondences in use are
defined there. A generalized eigenvalue of weight $j$ has
absolute value $Q^{j/2}$ under every complex embedding.
The Tate twist $(1)$ divides eigenvalues by $Q$.
Purity of a complex of weight $M$ means the upper weight
bound $M$ and the dual upper bound $-M$ for its Verdier
dual. On a point this says that cohomology in degree $i$
has weight $M+i$. Proper direct image preserves purity.
Smooth pullback preserves it and smooth surjective pullback
detects it \cite{WeilII,BBDperverse}. A smooth projective
variety has pure cohomology of weight $i$ in degree $i$.
When an alternating restriction complex has such groups
in each row indexed by $i$, the first differential stays
in the row and the later ones vanish by the weight difference.

Use middle perversity. On a smooth dense stratum of dimension
$d$ the perverse intersection complex of the closure restricts
to $K[d]$. A pure proper direct image of a shifted constant
sheaf on a smooth variety splits geometrically into shifts of
simple perverse sheaves. Its perverse cohomology of index $a$
is pure of weight $a$ plus the original weight
\cite[5.4.1--5.4.6]{BBDperverse}. We use ordinary geometric
maps with the action of Frobenius when calculating a filtration.

\subsection{Ribbons and covering varieties}

Fix a stable Borel pair $B\supset T$ and write $P_I=L_I U_I$
for the associated parabolic with unipotent radical $U_I$.
We recall the conventions of \cite[\S\S5--8]{DM}. The positive
braid monoid is generated by $S$ subject to the Coxeter braid
relations, without the order-two relations. Its length function
is denoted by $\ell$, as is the Coxeter length on $W$.
A simple ribbon $\underline u:I\to J$ has $u$ shortest in
$W_I u W_J$ and carries the simple roots of $J$ to those of
$I$. A positive ribbon has a factorization into these arrows.
Intertwining simple roots gives the braid relations
$\underline u\,s=s'\underline u$ for corresponding generators.
Use the $F$-equivariant Tits lifts of \cite[Proposition~7.14]{DM}
and their multiplicative extension to braids. Write a ribbon as
$\mathbf b=\underline u_1\cdots\underline u_l$ with successive
types $I_0=I,\ldots,I_l=\phi I$. Allow a step equal to one.
The cover $Y=\widetilde X_G(I,\mathbf b\phi)$ is the variety of
lists of cosets $g_jU_{I_j}$ with $g_lU_{I_l}=F(g_0)U_{\phi I}$
and
\[
         g_{j-1}^{-1}g_j\in U_{I_{j-1}}\dot u_j U_{I_j}.
\]
Set $b=u_1\cdots u_l$, $\dot b=\dot u_1\cdots\dot u_l$,
$F_I=\operatorname{Ad}(\dot b)F|_{L_I}$ and $M=L_I^{F_I}$.
Left multiplication by $\Gamma$ commutes with the right action
of $M$ by $g_j\mapsto g_j m_j$, where $m_0=m$ and
$m_j=\dot u_j^{-1}m_{j-1}\dot u_j$. The quotient $X$ is the
variety of the corresponding parabolic flags in relative positions
$u_j$ and $Y\to X$ is a finite torsor. Inserting intermediate
flags in a length-additive product gives canonical identifications
\cite[Theorem~6.2, Lemmas~7.11 and~7.18]{DM}. For $I=\varnothing$
the quotient is a complete-flag gallery.
We use the standard action of a left group on cohomology by
inverse pullback. For a right translation $y\mapsto ym$, direct
pullback is a left action $S_m$ and inverse pullback is a right
action. Thus on using the latter action on cohomology the
invariants of a contracted product are given by a balanced tensor
product. All finite group modules over $K$ are semisimple.

We use two properties of the parabolic construction.
First, a prefix of a ribbon can be moved past the remaining
factors by applying $F$ to that prefix. This induces a map of
covering varieties, compatible with the change of Levi by
the product lift of the prefix. On cohomology the map is
invertible \cite[Definition~7.21 and Lemma~7.22]{DM}.
Second, inserting a ribbon inside a Levi gives a contracted
product of the outer cover and the inner variety
\cite[Propositions~7.19 and~7.24]{DM}. Here $Y\times_M Z$
means the quotient of $Y\times Z$ by
$(y,z)\mapsto(ym^{-1},mz)$. Its compact cohomology is the
invariant part of the tensor product, by finite descent and
averaging.

\subsection{The contracted product in coordinates}

We give the identification of \cite[Proposition~7.19 and
Corollary~7.20]{DM} in a form allowing closed steps within the
Levi. Write $\psi$ for the map on the simple system of $I$
induced by $F_I$. Put $Q_J=L_I\cap P_J$ for $J\subseteq I$.
Use the notation $u_j,I_j,g_j$ of Section~\ref{sec:prelim},
and write $a_j=\dot u_1\cdots\dot u_j$ with $a_0=1$.

\begin{lemma}\label{lem:coordinate-product}
Let $Z$ be a gallery in $L_I$ with successive flag types
$J_0=J,\ldots,J_s=\psi J$ and last flag the $F_I$-image of
the first. It may have open or closed relative positions.
The gallery in $G$ formed by these steps followed by the
open ribbon $\mathbf b$ on the transported finer types is
isomorphic, equivariantly for $\Gamma$, to $Y\times_M Z$.
\end{lemma}
\begin{proof}
Write the Levi flags as $l_t Q_{J_t}$ and put
$J'_j=a_j^{-1}J_s a_j$ in the notation of simple systems,
so that $J'_0=J_s$ and $J'_l=\phi J$. The flags are
\[
  g_0l_tP_{J_t}\quad(0\le t\le s),\qquad
  g_j(a_j^{-1}l_s a_j)P_{J'_j}\quad(1\le j\le l).
\]
The expressions are independent of the representatives
modulo the relevant unipotent radicals. The final flag is
the $F$-image of the initial one by the endpoint condition
and $a_l=\dot b$. Replacing $(y,z)$ by $(ym^{-1},mz)$
does not change these flags.

Conversely, project the prefix to its common parabolic of
type $I$ and the remaining flags to the parabolics of types
$I_j$. This gives a point of $X$. Pull back along the torsor
$Y\to X$. In this trivialization each prefix flag is read
in $P_I/P_{J_t}=L_I/Q_{J_t}$ by multiplying by $g_0^{-1}$.
Its relative positions there are the prescribed ones,
by the Bruhat decomposition of $P_I$. This also handles closed
positions, since every element below a member of $W_I$ is in
$W_I$. At cut $j$ write the
two Levi refinements as $l,l'$ in the corresponding groups.
Since $g_{j-1}^{-1}g_j$ belongs to
$U_{I_{j-1}}\dot u_jU_{I_j}$, their relative position is
$u_j$ exactly when
\[
             l^{-1}\dot u_j l'\dot u_j^{-1}
                \in L_{I_{j-1}}\cap P_{J'_{j-1}} .
\]
Indeed $W_{J'_{j-1}}u_j W_{J'_j}=W_{J'_{j-1}}u_j$,
and multiplication by $u_j$ on the right adds lengths
on $W_{I_{j-1}}$. This forces precisely the transported
refinements in the display and recovers the $F_I$-condition
from the endpoint. These are morphisms in both directions,
since the displayed identifications of partial flag varieties
are algebraic and the representative formulas descend along
the subgroup torsors. On complete flags, inserting the flags
in a reduced expression of any open step uses the
length-additive isomorphism of \cite[Lemma~7.3]{DM}.
Descent along $Y\to X$ proves the assertion.
\end{proof}

\subsection{Hecke algebras and cells}

We recall two character facts. For $w\in W$ write $R_w$ for
the alternating $\Gamma$-character on the compact cohomology
of $X_G(\varnothing,\underline w\phi)$, the Deligne--Lusztig
character of the torus of type $w$ with trivial coefficient.
The characters $R_w$
satisfy the toral orthogonality formula \cite{DL}. In particular
$\langle R_w,R_w\rangle\le |W|$. The projection onto their span
preserves the degree of a unipotent character, since the
unipotent part of the regular character belongs to the span
\cite[(1.31)]{BMM}, \cite[\S3.3.23]{DMR}. In other words, if $\chi$ is a unipotent
irreducible of $\Gamma$, then $\chi(1)$ is the value at one
of its orthogonal projection onto the toral span.

Convolution on equivariant kernels on $\mathcal B^2$ integrates
over the middle flag of a triple. Its unit without an extra
shift is the constant sheaf of the diagonal. With a shift
$[-N]$ on convolution the unit is shifted by $[N]$. We use
the first convention in the flag filtration and the second
for perverse sheaves. Pullback to the graph of $F$ followed
by global sections is the complete-flag induction functor.
Its image generates exactly the unipotent part of the derived
category of $K\Gamma$-modules \cite[\S2.1]{BDR}.
In particular every individual cohomology group of an open
complete-flag gallery is unipotent
\cite[Proposition~3.3.10(i)]{DMR}. The alternating class of
such a gallery is $R_w$ for its Weyl image $w$, even for
a nonreduced word \cite[Corollary~7.32]{DM}.

We use the ordinary Hecke algebra of $(W,S)$ with braid
generators $T_s$ and $(T_s+1)(T_s-x)=0$. For positive real
$x$ its simples are labelled by the irreducibles of $W$
by deformation from $x=1$. In split principal series the
corresponding $\Gamma$-modules occur in functions on the
rational flags with multiplicity the dimension of the Weyl
label. On partial flags of type $I$ the multiplicity is
the dimension of the $W_I$-fixed space
\cite{DMbook,GeckMalle}. In type $A$ we use partitions
with the row partition giving the trivial representation.
Young's rule tests invariants of a Young subgroup by dominance
of partitions \cite{MathasHecke}. A partition dominates another
if the sum of its first $j$ parts is at least the corresponding
sum for every $j$.

For an irreducible unipotent character, its generic degree
specializes to its dimension at $q$. Its valuation $a_\rho$
and degree $A_\rho$ are constant on its family. The two-sided
cells of $W$ are the equivalence classes for the preorder
generated by occurrence of a Kazhdan--Lusztig basis vector in
left or right products of another basis vector. The basis
with simple vector $x^{-1/2}(1+T_s)$ corresponds to the
intersection complexes of orbit closures \cite{KLgeometry}.
The ideals for downward closed unions of cells are stable
under convolution. On the quotient for the cell corresponding
to $\rho$ in the convention of \cite[\S2.2]{BDR}, convolution
by the normalized full twist is isomorphic geometrically to
shift by $-2(N-A_\rho)$ \cite[Theorem~1.1]{BDR}.
Section~\ref{sec:half-pure} determines the weight carried
by this shift.

For a cyclic orbit of $s$ factors use the generic degree
of the group for the return map with $x$ replaced by $x^s$,
then multiply over the orbits. Thus $N,a,A$ all acquire the
same factor $s$ on an orbit
\cite[\S3.3.23 and proof of Proposition~3.3.27]{DMR}.

We use the following cell conventions. The ideal of a set of
cells closed under passage to smaller cells is the thick
subcategory generated by the intersection complexes of those
cells. Here thick means triangulated and closed under taking
direct summands. The orbit closures have connected stabilizers
on their strata, so the equivariant simple perverse sheaves
are indexed by the orbits. The ideals can be tested on their
perverse composition factors \cite[\S1.4]{BDR}. In the
normalization of \cite[\S2.2]{BDR}, the cell attached to
$\rho$ is the one for the sign twist of the associated Weyl
family. The right adjoint of flag induction sends $\rho$ to
the ideal of that cell and is right orthogonal to the strictly
smaller ideal. These are the properties of
\cite[Proposition~2.1]{BDR} used below. For the
Kazhdan--Lusztig structure constants, Lusztig's $a$-function
is the maximum degree in the square-root parameter of a
coefficient of the given basis vector in a product of two
basis vectors. We use its constancy on a two-sided cell,
the reversal of cell order under multiplication by $w_0$,
and the bound $a(x)\le\ell(x)-2\deg P_{1,x}$ for the
Kazhdan--Lusztig polynomial $P_{1,x}$
\cite[\S\S13--15]{LusParameters}, \cite[\S4]{EHfull}.

\subsection{Flag traces and central quotients}\label{sec:coeff-rotation}

Use the embedding of algebraic numbers in $K$ and a complex
realization for character values. For a positive braid $z$
on complete flags, let $T_z$ be the product of its Hecke
generators. For a $\phi$-stable Weyl label $E$ choose an
extension $\widetilde E$ with the diagram acting by an operator
of finite order. Write $\widetilde E_x$ for the corresponding
deformation to the Hecke algebra, using the same order and
specialization at $x=1$. The trace polynomials and this
deformation are those of
\cite[paragraph before Proposition~7.30 and Corollary~7.31]{DM}.
On that simple module $T_{w_0}^2$ acts as $x^{k_E}$ where
$k_E=2N-a_E-A_E$. Moreover $k_E=k_\chi$ for each $\chi$
paired nontrivially with the almost character
\[
 R_{\widetilde E}=\frac1{|W|}\sum_{w\in W}
    \operatorname{Tr}((w\phi)^{-1}\mid\widetilde E)R_w
\]
by \cite[proofs of Lemma~9.3 and Proposition~9.4]{DM}. In particular
the product of the almost character and the twisted Hecke
trace is unchanged by changing the extension.

For a complete-flag word $z$ the coefficient of $\rho^\vee$ in
\[
                  \sum_E R_{\widetilde E}
                   \operatorname{Tr}(T_z\phi\mid\widetilde E_x)
\]
is the weighted Euler polynomial $P_\rho(z)|_{h=-1,t=x}$.
A closed simple letter uses $1+T_s$, by stratification.
Here is the convention behind the identity. Choose $n$ so
that $F^n$ is split, the diagram and all data have returned
and the finite-order phases in \cite[Corollary~7.31]{DM}
are killed. At $x=q^{nj}$ for all sufficiently large $j$
that corollary gives the alternating trace of $(F^{nj})^*$
on the multiplicity space. Direct pullback by a group element
represents its inverse in the finite group module, accounting
for the dual. Since the Hecke traces are polynomials in
$x^{1/2}$, equality for these $j$ identifies coefficients
of all nonzero exponential bases by a Vandermonde determinant.
Grouping the bases by weight gives the assertion even in
the presence of generalized eigenvectors. It also gives
the specialization at $j=0$. For $z=\underline w$ this
specialization is $R_w$, a self-dual virtual character.
More explicitly, let $c_E$ be the coefficient of the twisted
trace for the chosen extension. At $x=1$ the formula gives
\[
  R_w=\sum_E c_E\operatorname{Tr}(w\phi\mid\widetilde E)
                        \qquad(w\in W).
\]
Orthogonality on the coset gives $c_E=R_{\widetilde E}$
with the inverse argument in our definition. Since each
$R_w$ is self-dual, the coefficients of $\xi$ and
$\xi^\vee$ agree in every $c_E$. This is the trace
normalization used in \cite[proof of Proposition~3.3.27]{DMR}.

We will pass between reductive groups with the same adjoint
form. Pullback of finite group characters along the adjoint
quotient identifies their unipotent labels. Indeed it takes
each toral character to the corresponding one by the flag
description, preserving their inner products. For the adjoint
group the sum $U=\sum_{\chi}\chi(1)\chi$ over unipotent
irreducibles belongs to this span, by degree preservation under
uniform projection. For a permuted product this follows also
by projection to one factor per orbit and its return map.
Write $r$ for pullback. Then
\[
 0=\|rU\|^2-\|U\|^2=
 \sum_{\chi,\eta}\chi(1)\eta(1)
       \big(\langle r\chi,r\eta\rangle-\delta_{\chi\eta}\big).
\]
Every summand is nonnegative, so the pullbacks are distinct
irreducibles and exhaust the unipotent labels by toral
detection. This argument does not require surjectivity on
rational points.

\subsection{The adjunction filtration}\label{sec:coeff-small}

We use the complete-flag filtration of
\cite{ZConcentration} in a form adapted to two-sided cell
ideals. We supply the geometric argument to keep track of the
two positions and to allow arbitrary input complexes.

Let $\mathcal B=G/B$ have dimension $N$ and let
$K=\overline{\mathbb Q}_\ell$.  Ignore Tate twists in this subsection.
In $D_G^b(\mathcal B^2,K)$ take convolution
$A*B'=p_{13!}(p_{12}^*A\otimes p_{23}^*B')$ without a shift.
For the inclusion $j_w$ of the orbit of relative position $w$ write
\[
       \Delta_w=j_{w!}K[\ell(w)],\qquad
       \nabla_w=Rj_{w*}K[\ell(w)].
\]
We suppress the convolution sign.  These objects differ by a
common shift from the perverse normalization.  A filtration means
a finite succession of distinguished triangles.

Write $\mathcal T(A)=p_*f^*A$ in the equivariant category of the
coset $GF$ for the maps
\[
 p:\mathcal B\times GF\to GF,\qquad
 f:(P,gF)\longmapsto(P,gF(P)).
\]
We identify this category with the derived category of
$K\Gamma$-modules by the Lang equivalence.  The fibre at $F$
computes the complete-flag cohomology.  The morphism $p$ is
proper and $f$ is smooth of relative dimension $D=\dim G-N$.
Indeed the choice of $g$ carrying the given flag $F(P)$ to the
second flag is a torsor under a Borel subgroup.  Smoothness does
not require the differential of $F$ to vanish.
The left adjoint of $\mathcal T$ is
$\mathcal L=f_!p^*[2D]$ up to twist.

\begin{lemma}\label{lem:coeff-filt}
The complex $\mathcal L\mathcal T(A)$ has a filtration with terms
\[
      \Delta_x A\Delta_{\phi(x)^{-1}}[j],
       \qquad x\in W,\qquad j\geq0,
\]
allowing finite multiplicities.  For each $x$ the shift zero
comes from a one-dimensional top compact cohomology group.
\end{lemma}
\begin{proof}
Base change for $p$ gives pairs $P,Q$ of complete flags with a
common $gF$.  Put $P'=gF(P)$ and $Q'=gF(Q)$.  Stratify by the
position $x$ of $P,Q$.  The position of $Q',P'$ is
$\phi(x)^{-1}$.  For fixed flags with these two positions,
the choices of $g$ form a torsor under an intersection of two
Borel subgroups of dimension $D-\ell(x)$.  This group is smooth
and connected, with a torus and the common positive root groups.
The torsor description is locally trivial in the \'{e}tale topology
by choosing sections for the two orbit maps of $G$.  Its transition
maps are left and right translations in that connected stabilizer.
They act trivially on compact cohomology, and the same description
gives the constant equivariant cohomology sheaves.  The finite
truncation filtration therefore suffices, with no splitting
assumption on the equivariant derived direct image.

The coefficient is $A$ at $(Q,Q')$.  Projecting to $(P,P')$
after integration over this torsor gives the indicated convolution
by the projection formula.  A compact cohomology group of degree
$m$ contributes the shift $2D-m-2\ell(x)$, which is nonnegative.
The top group has dimension one by connectedness and smoothness.
\end{proof}

Passing to perverse normalization replaces
$\Delta_x$ by $\Delta_x[N]$ and $*$ by $*[-N]$.
The functor on the Frobenius graph is unchanged. In
particular the filtration preserves every two-sided ideal
in either convention.

\subsection{Bimodules and marked closures}

We use the equivariant hypercohomology description of
intersection complexes and their products in characteristic
zero \cite{BY,Soergel,EW,EWHodge}. On the additive category
of convolutions of simple closed positions, shifts and
summands, it identifies geometric morphisms with graded
bimodule maps. The coefficient ring is the symmetric algebra
of the character space of $T$ with linear forms of degree
two. The simple closed step uses extension and restriction
of scalars along the ring of invariants of its reflection.
Section~\ref{sec:recognition} gives the gradings. We use the
diagrammatic presentation \cite{EliasTL,EW} and gluing of
crossingless matchings by tensor product over the arc
algebra \cite{KhTangles}. In the circle algebra
$K[X]/(X^2)$ the dot is multiplication by $X$ of degree two.
Multiplication and its Frobenius adjoint give the maps for
joining and splitting circles. A marked arc carries the
circle action. Reducing at that mark means taking the quotient
by its dot. For a knot this reduced homology is invariant
under based isotopy \cite[\S3]{KhPatterns}. With the convention
$[1\to U_i]$ at a positive crossing, where $U_i$ joins
positions $i,i+1$ at the top and at the bottom, the
cohomological degree of a resolution with $d$ one-resolutions
is $d-n_-$ if the oriented diagram has $n_-$ negative crossings.
We give the marked summand of \cite[Lemma~4.1]{MS} in our
two gradings in \eqref{eq:marked-block}.

\section{Half twists and pure equivariant complexes}\label{sec:half-pure}

Let $\mathcal B$ be the flag variety of a connected reductive group
$G$ and put $N=\dim\mathcal B$. Let $F$ be a Steinberg endomorphism,
let $\Gamma=G^F$ and fix a split power $\Phi=F^\delta$ over the
field of size $Q=q^\delta$. We use $K=\overline{\mathbb Q}_\ell$,
where $\ell$ differs from the defining characteristic. All weights
are relative to $Q$. We denote the positive lift of the longest
element $w_0$ of the Weyl group $W$ by $\Delta$, and put
$\pi=\Delta^2$.

We use the normalization of Bonnaf\'e, Dudas and Rouquier
\cite[\S\S1--3]{BDR}. The category
$\mathcal D=D^b_G(\mathcal B\times\mathcal B,K)$ has convolution
\[
 \mathcal M\odot\mathcal K
   =Rp_{13!}(p_{12}^*\mathcal M\otimes p_{23}^*\mathcal K)[-N],
\]
where the $p_{ij}$ are projections from $\mathcal B^3$.
For the inclusion $j_x$ of the orbit of relative position $x$, set
\[
 \begin{split}
  D(x)&=(j_x)_!K[N+\ell(x)],\\
  D^*(x)&=R(j_x)_*K[N+\ell(x)],\\
  L(x)&=(j_x)_{!*}\bigl(K[N+\ell(x)]\bigr).
 \end{split}
\]
We use the constant Weil structure on the orbit in each case.
The notation $D$ extends to positive braids by convolution, so
$D(\Delta)=D(w_0)$. A Weil structure on an equivariant complex is
understood with respect to simultaneous Frobenius pullback on the
group and the space. On the action nerve this uses the split
power on each factor of $G^a\times\mathcal B^2$ in every
simplicial degree $a$. These maps are universal homeomorphisms,
so this pullback is an equivalence. Passing to a larger split
power does not change the normalized weights. Let $\iota(B)=(B,F(B))$ and write
\[
 T(\mathcal K)=R\Gamma(\mathcal B,\iota^*\mathcal K),\qquad
 T_\rho^i(\mathcal K)=
  \operatorname{Hom}_{\Gamma}(\rho,H^iT(\mathcal K))
\]
for a unipotent irreducible $\rho$ with trivial Weil structure on its
coefficient space. This is the induction functor of
\cite[Proposition~2.3]{BDR} in the finite group model. For mixed
complexes put
\[
 \mathcal H_\rho(\mathcal K)
   =\sum_{i,j}h^it^{j/2}\dim\operatorname{Gr}^W_jT_\rho^i(\mathcal K).
\]
In this formula $\operatorname{Gr}^W_j$ records weight $j$, including
generalized eigenspaces. The valuation $a_\rho$ and degree $A_\rho$
of the generic degree of $\rho$ give the integers
\[
 r_\rho=N-A_\rho,\qquad
 k_\rho=2N-a_\rho-A_\rho=N+r_\rho-a_\rho.
\]

\subsection{The weight shift on the full twist}

We record the kernel form of the full-twist argument in
\cite[\S7]{ZConcentration}. A mixed complex here can have either
positive or negative cohomological degrees.

\begin{lemma}\label{lem:half-full}
For every mixed equivariant complex $\mathcal K$ one has
\[
 \mathcal H_\rho(D(\pi)\odot\mathcal K)
       =h^{2r_\rho}t^{k_\rho}\mathcal H_\rho(\mathcal K).
\]
\end{lemma}
\begin{proof}
Write $\mathfrak c=\mathfrak c_\rho$ for the two-sided cell
in the convention of \cite[Remark~2.2 and proof of Theorem~4.2]{BDR}.
For Lusztig's $a$-function on cells we then have
$a(\mathfrak c)=r_\rho$ and $a(w_0\mathfrak c)=a_\rho$,
using also \cite[Proposition~4.17 and Lemma~4.18]{EHfull}.
Use the quotient
\[
 \mathcal Q=\mathcal D_{\le\mathfrak c}/\mathcal D_{<\mathfrak c}
\]
of \cite[\S1.4]{BDR}. The two subcategories are specified by the
simple factors of perverse cohomology. Perverse truncation therefore
descends to the quotient, with heart the corresponding Serre quotient.
Its simple objects are the images of $L(x)$ for $x\in\mathfrak c$.
Here we use connectedness of the orbit stabilizers.

Set $P(\mathcal M)=(D(\pi)\odot\mathcal M)[2r_\rho]$. By
\cite[Theorem~1.1]{BDR} there is a geometric natural isomorphism
$u:\operatorname{Id}\to P$ on $\mathcal Q$. We recall the Weil
scalar on simple objects. Write $\mathcal F=\Phi^*$ for simultaneous
pullback. Transporting the standard structure of $P(L(x))$ along
$u_{L(x)}$ gives a scalar times the standard structure of $L(x)$.
To compute it, take $(-1)^N$ times the alternating trace of $\Phi$ on
rational pairs of flags. In the Hecke algebra with basis of orbit
indicators $T_x$ and relation $(T_s+1)(T_s-Q)=0$, convolution
becomes multiplication. The trace of $D(\pi)$ is $T_{w_0}^2$.
The IC stalk formula \cite{KLgeometry} sends $L(x)$ to a nonzero
multiple of the Kazhdan--Lusztig basis element with normalization
$b_s=Q^{-1/2}(T_s+1)$. These basis elements remain linearly
independent by triangularity. The shift $[2r_\rho]$ has positive
sign. In the cell quotient the scalar is consequently
\[
 Q^N(Q^{-1/2})^{2(a_\rho-r_\rho)}=Q^{k_\rho}
\]
by \cite[Definitions~4.19, 4.22 and Corollary~4.26]{EHfull},
with $H_s=Q^{-1/2}T_s$. Indeed the geometric isomorphism specifies
exactly one surviving simple and its degree. All other constituents
contribute to lower cells, as one sees by taking the Frobenius-stable
socle filtrations of perverse cohomology. The same computation on
shifted simples and over every extension of the split field gives
the scalar $Q^{mk_\rho}$ for the $m$th power of Frobenius.

Let $A=\operatorname{Res}_F(\rho)$ for the right adjoint of $T$ in
\cite[\S2.1]{BDR}. The correspondence defining the adjunction is over
the split field. More precisely $\Phi$ acts simultaneously
on $G$ and on the varieties, and fixes $\Gamma$ pointwise.
The graph description \cite[Proposition~2.3]{BDR} and
invariance under universal homeomorphisms give
$T\Phi^*\simeq T$. Since $\Phi^*$ is an equivalence, passing
to right adjoints gives the Weil isomorphism $\Phi^*A\simeq A$
used in the adjunction. By \cite[Proposition~2.1]{BDR}, $A$ belongs to
$\mathcal D_{\le\mathfrak c}$ and is right orthogonal to
$\mathcal D_{<\mathfrak c}$, the latter assertion by adjunction.
The same holds for $P(A)$ since convolution by $D(\pi)$ preserves
the two ideals in both directions. Maps to such targets lift uniquely
from the quotient, since each arrow inverted in the quotient induces
an isomorphism on Hom into a right orthogonal target. In particular
$u_A$ lifts to a geometric isomorphism, as in
\cite[Corollary~1.3]{BDR}.

We explain why one may choose this isomorphism in the generalized
$Q^{k_\rho}$-eigenspace of Frobenius. In $\mathcal Q$, comparison of
$u$ with its $m$th Frobenius transform gives a natural automorphism
of $\mathcal F^m$ by taking the composite
\[
 \mathcal F^m\xrightarrow{\mathcal F^m u}\mathcal F^m P
    \xrightarrow{\ \sim\ }P\mathcal F^m
    \xrightarrow{u^{-1}\mathcal F^m}\mathcal F^m .
\]
The middle map is the Weil identification. Since $\mathcal F^m$ is
an equivalence, this is the value on its target of an endomorphism
$Z_m$ of the identity. Thus $\Phi^m(u_A)=u_A Z_m(A)$ in the quotient,
using naturality for the Weil identification of $A$. On shifted
simples $Z_m=Q^{mk_\rho}$, including $Z_0=1$.

The space $\operatorname{Hom}_{\mathcal D}(A,P(A))$ is finite
dimensional, by the lift of $u_A$ and the adjunction
$\operatorname{End}_{\mathcal D}(A)=
\operatorname{Hom}_{D^b(K\Gamma)}(T(A),\rho)$.
Let $p(X)=\sum_m p_m X^m$ be a polynomial giving the primary
projection for $Q^{k_\rho}$ on this space, with $p(Q^{k_\rho})=1$.
This value may also be prescribed if the primary space is zero.
In the quotient the projected arrow is
\[
 v_A=p(\Phi)u_A=u_A(1+Z(A)),\qquad Z=\sum_m p_m Z_m-1.
\]
The natural transformation $Z$ is zero on shifted simples and hence
nilpotent on each object. In fact, for a triangle whose outer terms
are killed by $Z^a$ and $Z^b$, the $b$th power on its middle term
factors through the first term. Naturality then kills it after a
further $a$ powers. Apply this argument to composition series and
perverse truncations. It follows that $v_A$ is an isomorphism in
the quotient, and hence in $\mathcal D$ by the same lifting property.

Postcomposition by $v_A$ followed by cancellation of $D(\pi)$ gives
\[
 \operatorname{Hom}_{\mathcal D}
     (D(\pi)\odot\mathcal K[i],A)
 \ \simeq\
 \operatorname{Hom}_{\mathcal D}
     (\mathcal K[i-2r_\rho],A).
\]
As a linear map it lies in the generalized $Q^{k_\rho}$-eigenspace,
since composition and convolution respect Frobenius. Such a map
carries the generalized $\lambda$-eigenspace into the generalized
$Q^{k_\rho}\lambda$-eigenspace, by equivariance of evaluation.
Invertibility makes the inclusions equalities. By adjunction the two
spaces are the duals of $T_\rho^i(D(\pi)\odot\mathcal K)$ and
$T_\rho^{i-2r_\rho}(\mathcal K)$, respectively. This proves the
formula without any assumption on Jordan blocks.
\end{proof}

\subsection{A single weight in each degree}

\begin{lemma}\label{lem:half-pure-ind}
If $\mathcal K$ is a pure equivariant complex of weight $M$, then
$H^iT(\mathcal K)$ is pure of weight $i+M$. If $\mathcal M$ is also
pure, of weight $M'$, their convolution is pure of weight $M+M'-N$.
\end{lemma}
\begin{proof}
Use the weight formalism of \cite[\S5]{BBDperverse}. The map
\[
 G\times\mathcal B\longrightarrow\mathcal B^2,\qquad
 (g,B)\longmapsto(gB,gF(B))
\]
is smooth. At $g=1$ the differential on vectors from
$x,y\in\operatorname{Lie}(G)$ gives the classes of $x+y$ and
$x+dF(y)$ modulo the Lie algebras of $B$ and $F(B)$, respectively.
These classes can be prescribed independently since $1-dF$ is
invertible, a power of $dF$ being zero. The other points follow by
translation. By equivariance this pullback is also the pullback of
$\iota^*\mathcal K$ along the smooth surjective projection to
$\mathcal B$. Purity can be tested after such a pullback, by stalks
and smooth duality. The first statement follows by properness of
$\mathcal B$.

For the second statement fix a split flag $B_*$. Restricting an
equivariant complex to a pair with one flag fixed at $B_*$ preserves
purity. This follows by the same argument with the smooth map
$(g,B)\mapsto(gB,gB_*)$ or its transpose. Pull back the integrand
before the shift along the smooth surjection
\[
 G\times\mathcal B^2\longrightarrow\mathcal B^3,\qquad
 (g,B,C)\longmapsto(gB,gB_*,gC).
\]
It is the exterior product of the two restrictions and the constant
sheaf on $G$. Now use proper pushforward along $p_{13}$ and the shift
$[-N]$.
\end{proof}

\begin{theorem}\label{thm:half-pure}
For every pure equivariant complex $\mathcal K$ of weight $M$,
the space $T_\rho^i(D(\Delta)\odot\mathcal K)$ is pure of weight
\[
                         i+M+N-a_\rho .
\]
Suppose in addition that $w_0$ is central in $W$. Let $E$ be the
unsigned Ennola involution of \cite[Conjecture~3.3.26]{DMR},
so $E(\rho)=(-1)^{A_\rho}\sigma_G(\rho)$ in the signed notation of
\cite[Theorem~3.3]{BMM}. Then
\[
 \mathcal H_\rho(D(\Delta)\odot\mathcal K)
       =h^{r_\rho}t^{k_\rho/2}\mathcal H_{E(\rho)}(\mathcal K).
\]
\end{theorem}
\begin{proof}
Let $P_{x,y}(z)$ denote the Kazhdan--Lusztig polynomials.
Use $z$ for the Tate twist $(-1)$ in the Grothendieck group of
mixed perverse sheaves. Then
\[
 [D(\Delta)]=\sum_{v\in W}P_{1,w_0v}(z)[L(v)].
\]
Indeed the IC stalk formula \cite{KLgeometry} gives
\[
 [L(y)]=\sum_{x\le y}(-1)^{\ell(y)-\ell(x)}
                     P_{x,y}(z)[D(x)].
\]
Triangular inversion gives the first formula, equivalently the
longest-element expansion used in \cite[Proposition~4.21]{EHfull}.
The orbit inclusions are affine, so $D(\Delta)$ is perverse and the
first formula counts its actual composition factors after
semisimplification. In particular a factor $L(v)(-i)$ satisfies
\[
 \ell(w_0v)-2i\ \ge\
 \ell(w_0v)-2\deg P_{1,w_0v}\ \ge\ a(w_0v)
\]
by Lusztig's property P1, as in \cite[Proposition~4.10]{EHfull}.

We claim that $T_\rho^*(L(v)\odot\mathcal K)$ vanishes whenever
$a(w_0v)<a_\rho$.
We give a proof that does not require the cell of $v$ to
be $F$-stable. Write $\mathcal L$ for the left adjoint of
$T$ from Section~\ref{sec:coeff-small}, and use again the
right adjoint applied to $\rho$, namely
$A=\operatorname{Res}_F(\rho)$. For every two-sided cell
$\mathfrak d$, the composite $\mathcal L T$ preserves
$\mathcal D_{\le\mathfrak d}$. Indeed the filtration in
Lemma~\ref{lem:coeff-filt} holds for every input and its
terms are two-sided convolutions up to shifts and twists.
The cell subcategory is a two-sided ideal
\cite[\S\S1.3--1.4]{BDR}.

Suppose the indicated cohomology is nonzero. Then $A\ne0$
by adjunction. Since the identity of $A$ gives a nonzero
map $T(A)\to\rho$, semisimplicity over $K\Gamma$ makes $\rho$
a summand of $T(A)$. Thus
$\mathcal L(\rho)\in\mathcal D_{\le\mathfrak c_\rho}$.
Also $\rho$ is a summand, up to shift, of
$T(L(v)\odot\mathcal K)$. The same filtration places
$\mathcal L(\rho)$ in $\mathcal D_{\le v}$, the ideal of
the cell of $v$. This object is nonzero by left adjunction
and is left orthogonal to $\mathcal D_{<\mathfrak c_\rho}$.
Indeed $T$ takes that ideal to complexes without $\rho$
by the right orthogonality of $A$.
If $\mathfrak c_\rho\not\le_{LR}v$, the intersection of
the two ideals lies in $\mathcal D_{<\mathfrak c_\rho}$,
contradicting the identity of $\mathcal L(\rho)$.
Hence $\mathfrak c_\rho\le_{LR}v$. Multiplication by $w_0$
reverses the cell order, and the $a$-function is decreasing
for that order \cite[Propositions~4.3, 4.17 and Lemmas~4.18,
4.20]{EHfull}. It follows that
$a(w_0v)\ge a(w_0\mathfrak c_\rho)=a_\rho$, proving the claim.

Every contributing factor $L(v)(-i)$ of $D(\Delta)$ thus has weight
\[
 N+\ell(v)+2i\le 2N-a(w_0v)\le 2N-a_\rho.
\]
By Lemma~\ref{lem:half-pure-ind} and the exact sequences of the
filtration, weight minus degree for
$T_\rho^*(D(\Delta)\odot\mathcal K)$ is at most $M+N-a_\rho$.

For the opposite inequality the arithmetic convolution inverse is
\[
 D(\Delta)^{-1}=D^*(w_0)(N)=\mathbb D D(\Delta)(-N),
\]
where $\mathbb D$ denotes Verdier duality on $\mathcal B^2$.
Indeed the geometric inverse is given by
\cite[\S1.1, formula~(2)]{BDR}. For a simple reflection the
convolution on the diagonal integrates over a punctured panel
$\mathbb A^1$, giving a factor $K(-1)$ after accounting for the
shifts. Composition along a reduced expression yields the twist
$(N)$ in the inverse. Since the dual of $L(v)(-i)$ is
$L(v)(N+\ell(v)+i)$, precisely the same cell bound shows that
every contributing factor of the inverse has weight at least
$a_\rho$. Weight minus degree for
$T_\rho^*(D(\Delta)^{-1}\odot\mathcal K)$ is therefore at least
$M-N+a_\rho$. Apply Lemma~\ref{lem:half-full} and use
$D(\pi)\odot D(\Delta)^{-1}=D(\Delta)$. The lower bound becomes
\[
              M-N+a_\rho+2k_\rho-2r_\rho=M+N-a_\rho,
\]
which agrees with the upper bound.

Now suppose $w_0$ is central. The half-twist Euler identity of
\cite[Proposition~3.3.27]{DMR} extends linearly to an arbitrary mixed equivariant kernel.
Indeed the orbit stabilizers are connected, so the ordinary
cohomology sheaves of its restriction to each orbit are
constant with a Weil structure. Stratification and truncation
therefore express its class as a sum of standard classes
$[D(x)]$ with coefficients in the Grothendieck group of
Weil vector spaces. Taking weighted Euler characteristics
is additive in triangles. Applying the identity on the
standard classes and inserting their shifts gives
\[
 \left.\mathcal H_\rho(D(\Delta)\odot\mathcal K)\right|_{h=-1}
   =(-1)^{r_\rho}t^{k_\rho/2}
      \left.\mathcal H_{E(\rho)}(\mathcal K)\right|_{h=-1}.
\]
The sign here includes the extra shift $[N]$ for the new factor in
the kernel normalization. By Lemma~\ref{lem:half-pure-ind} the
weight minus degree on the right before translation is $M$.
As $k_\rho-r_\rho=N-a_\rho$, both sides before Euler specialization,
with the displayed translation restored, have the same unique
possible degree at each weight. The signed coefficients therefore
determine the actual multiplicities, proving the second assertion.
\end{proof}

For example, let $b$ be a list of closed relative positions with
rationally smooth orbit closures and total length $L$. Write
$H_\rho(b)$ for the polynomial obtained from $H_c^i(X(b),K)$
with exponent $i$ on $h$ and half the weight on $t$. Inserting the
open position $w_0$ first gives, for central $w_0$,
\[
 H_\rho(\Delta b)
     =h^{2N-A_\rho}t^{N-(a_\rho+A_\rho)/2}H_{E(\rho)}(b).
\]
Indeed the product of the corresponding $L(x)$ is pure of weight
$N+L$ by Lemma~\ref{lem:half-pure-ind}. The normalized intersection complex on a
rationally smooth orbit closure is the shifted constant sheaf.
Proper base change or \cite[Proposition~3.1]{BDR} therefore gives
\[
 \begin{aligned}
 T(\mathcal K)&=R\Gamma_c(X(b),K)[N+L],\\
 T(D(\Delta)\odot\mathcal K)&=R\Gamma_c(X(\Delta b),K)[2N+L].
 \end{aligned}
\]
The same proof applies to any list of closed positions with their
intersection complexes, each normalized to restrict to the
unshifted constant sheaf on its open orbit before the gallery shift.

\section{Relative powers of the half twist}\label{sec:relative-half}

When the angle is an integral multiple of $\pi$, the degrees
of the nonzero multiplicity spaces in
the parabolic cover can be read off from the
generic degrees alone. We allow any diagram action, any
unipotent coefficient and any parabolic type, including the
extendable case. The argument uses the full-twist translation
of \cite{BDR,ZConcentration}, the relative construction of
\cite[\S\S9 and~12.2]{ZConcentration} and the half-twist purity proved
above. For the factorization of a full twist in type $A$ see
\cite[proof of Corollary~3.2, (3.3)]{DudasA}. Compare also
the constant-coefficient calculation
\cite[(87.1)--(87.3)]{BZ} and the removal of inner twists in
\cite[\S6]{ZRepeated}.

For a unipotent label $\xi$ write
\[
 D_\xi=2N_\xi-A_\xi,\qquad k_\xi=D_\xi-a_\xi
\]
with $N_\xi$ taken in its own group. Use the same symbols for
ordinary Weyl labels. For a gallery $b$ on complete flags
let $P^G_\xi(b)$ denote its multiplicity polynomial as in the
introduction, using the group and endomorphism in force.
For a ribbon $\mathbf b$ at $I$ put
\[
 Y_{\rho,\mu}(\mathbf b)=\sum_{i,j}h^i t^{j/2}
   \dim\operatorname{Hom}_\Gamma\bigl(
   V_\rho,\operatorname{Gr}^W_j(H_c^i(Y,K)\otimes_{KM}V_\mu)\bigr).
\]
Here $V_\rho$ affords $\rho$. Denote the
$\Gamma$-module $H_c^i(Y,K)\otimes_{KM}V_\mu$ by
$\mathcal V_{\mu^\vee}^i$. Equivalently it is the multiplicity
space for $\mu^\vee$ under direct pullback along right translation.
A split power defining the cover and commuting with both finite
group actions is used to take weights. All polynomial identities
below are independent of the choice of that power.

\begin{theorem}\label{thm:relative-half}
Let $\mathbf b$ be a positive ribbon from $I$ to $\phi I$
with $\phi^d I=I$ and $(\mathbf b\phi)^d=\Pi_I^k\phi^d$
for positive integers $d,k$.
Suppose $m=2k/d$ is an integer. Let $\mu$ be any irreducible unipotent character
of $M$. Only unipotent $\rho$ occur, and for each of them
\begin{equation}\label{eq:relative-half}
  Y_{\rho,\mu}(\mathbf b)=
  \left|\sum_i(-1)^i\dim\operatorname{Hom}_\Gamma
               (V_\rho,\mathcal V_{\mu^\vee}^i)\right|
       h^{m(D_\rho-D_\mu)}t^{m(k_\rho-k_\mu)/2}.
\end{equation}
In particular the multiplicity is given by the absolute
value of the ordinary virtual induction coefficient. The
hypothesis of centrality of $w_0$ is unnecessary.
\end{theorem}

We first describe a family of tests. Use an indeterminate $v$
and the ordinary equal-parameter Hecke algebra at $v^2$. For
a word $B=\bar s_1\cdots\bar s_l$ of closed simple positions put
\[
                       T_B^+=\prod_{j=1}^l(1+T_{s_j}).
\]
Here the subscript indexes the successive letters. For any
diagram action $\phi$ put
$\alpha=\operatorname{Ad}(w_0)^m\phi$ on $W$.
A Weyl label $E$ is $\alpha$-stable if and only if it is
$\phi$-stable. On its deformed simple module use a finite-order
extension operator $\phi_E$ for $\phi$ as in
Section~\ref{sec:coeff-rotation}, specializing at $v=1$
to the chosen Weyl group extension. Set
\[
   C_E=v^{-m k_E}T_{w_0}^m\phi_E,\qquad
   f_E(B;v)=\operatorname{Tr}(T_B^+ C_E\mid E_{v^2}).
\]
This operator implements $\alpha$. Its order is finite, since
$T_{w_0}^2=v^{2k_E}$ on this module and $\phi_E$ commutes with
$T_{w_0}$. Calculations on simple modules may be performed
over an algebraic closure of the rational function field.

\begin{lemma}\label{lem:relative-tests}
For each unipotent $\xi$ there are constants $a_{\xi E}$,
independent of $h,t,B$, such that
\begin{equation}\label{eq:normalized-test}
     h^{-mD_\xi}t^{-m k_\xi/2}P^G_\xi(B\Delta^m)
                =\sum_E a_{\xi E} f_E(B;-h t^{1/2}).
\end{equation}
The functions $f_E$ of $B$ are linearly independent over the
coefficient field with the variables adjoined. Each row on the
left is nonzero for at least one $B$. Furthermore, if
$\alpha I=I$, restriction to words in $I$ expresses each $f_E$
as a \emph{constant} linear combination of the analogous functions
for $W_I$ with the same induced automorphism $\alpha|_I$.
\end{lemma}
\begin{proof}
A cyclic move brings $\Delta^m$ to the front by moving $B$
past it. On closed steps this uses the same change of flags as
on open steps, with the allowed equalities transported by $F$.
It is a universal homeomorphism and respects the split power.
Products of closed simple kernels are pure by
Lemma~\ref{lem:half-pure-ind}. Applying
Lemma~\ref{lem:half-full} for the pairs of half twists and the
first assertion of Theorem~\ref{thm:half-pure} for a possible
remaining one shows that weight equals degree minus $ma_\xi$.
Indeed a full twist in unshifted gallery notation adds $2D_\xi$
to degree and $2k_\xi$ to weight. For a single half twist the
shift from the kernel to the gallery gives weight $i-a_\xi$
in degree $i$.

For the weighted alternating sum apply the complete-flag
character formula of Section~\ref{sec:coeff-rotation},
\cite[paragraph before Proposition~7.30 and Corollary~7.31]{DM}
and \cite[Corollaries~3.3.4(i), 3.3.8(i) and proof of
Proposition~3.3.27]{DMR}.
We use inverse pairing on the diagram coset, so the
extensions need not have rational character values.
Stratifying each closed letter
into its two positions gives $T_B^+$. At $h=-1$ the trace
for $E$ is the trace of $T_B^+ T_{w_0}^m\phi_E$ evaluated at
$v=t^{1/2}$. It is multiplied by the coefficient of $\xi^\vee$
in $R_{\widetilde E}$ with the convention of that section.
Whenever the coefficient is nonzero, $k_E=k_\xi$. To recover
the actual multiplicities from this alternating sum replace
$t^{1/2}$ by $-h t^{1/2}$ and multiply by $(-h)^{ma_\xi}$.
For weight $j=i-ma_\xi$ this replaces
$(-1)^i t^{j/2}$ by $h^i t^{j/2}$. The resulting coefficient
in \eqref{eq:normalized-test} is the same almost-character
coefficient times $(-1)^{mD_\xi}$.

The elements $T_B^+$ span the ordinary Hecke algebra by
expanding products of $T_s=(1+T_s)-1$. In the split generic
algebra the trace against an invertible operator on one
simple block is nonzero and is supported on that block.
This proves independence. Each unipotent label is detected
by an almost character, since the toral characters are
linear combinations of these by coset orthogonality. Hence
every row in \eqref{eq:normalized-test} is detected.

For the last assertion restrict $E_{v^2}$ to the parabolic
Hecke algebra. The operator $C_E$ permutes the isotypic
summands by $\alpha$, so only fixed summands contribute.
On a fixed summand $U_{v^2}\otimes A_{EU}$ it has the form
$C_U\otimes L_{EU}$, by Schur's lemma, for any finite-order
choice $C_U$ implementing the restricted automorphism.
If $a$ is a common multiple of the orders of $C_E$ and $C_U$,
then $L_{EU}^a=1$. Thus $\operatorname{Tr}(L_{EU})$
is a sum of roots of unity and is constant. This gives the
restriction formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relative-half}]
Write $\Delta_I=\underline{w_I}$. After cyclic moves, with
the coefficient transported along the moves, we may assume
\begin{equation}\label{eq:relative-word}
                 \Delta_I^m\mathbf b=\Delta^m,\qquad
                 \alpha I=I.
\end{equation}
Indeed the Garside arrow from $I$ in the ribbon category
is $\Delta_I^{-1}\Delta$, with target $w_0 I w_0$.
Its $m$-fold product is $\Delta_I^{-m}\Delta^m$ by
intertwining, and its square is $\Pi_I$. In the semidirect
category the given element is $(d,md)$-periodic for this
Garside map. By the first assertion of \cite[Theorem~3.12,
the paragraph following it and \S5]{DM} it is cyclically
conjugate to a $(1,m)$-periodic element, as asserted.
The units in the semidirect category are powers of the
diagram action. They preserve the $\phi$-coset and can be
realized by moving the entire ribbon around repeatedly.
For a prefix $\mathbf x$ from $I$ to $J$, put
$c=\operatorname{Ad}(\dot x^{-1})$. We have $cF_I=F'_Jc$,
where $F'_J$ is the Levi endomorphism after cycling. Indeed
$F(\dot x)=\dot{\phi(x)}$ in the compatible lifts. Hence the
transport preserves the root data with endomorphism and the
generic degrees. For a common split power $F^n$ fixing the
lifts, write $F_I^n=\operatorname{Ad}(a)F^n$ on the Levi with
$a=\dot b F(\dot b)\cdots F^{n-1}(\dot b)$. Then $F^n(a)=a$,
so $a$ has finite order. Multiplying $n$ by this order, and
doing the same for the finitely many rotated lifts, gives a
common power literally equal to the split power on every
Levi. The cyclic maps on the covers commute with this power,
so all the identifications preserve weights.

Let $\phi_I$ be the diagram action of $F_I$. On $W_I$ we have
$\operatorname{Ad}(w_I)^m\phi_I=\alpha|_I$ by
\eqref{eq:relative-word}. Thus the operator to use for a
stable inner label $U$ is
$C_U=v^{-m k_U}T_{w_I}^m\phi_{I,U}$, where $\phi_{I,U}$
is the finite-order extension operator for $\phi_I$.
The operator $C_U$ implements $\alpha|_I$ even when
$\phi_I\ne\alpha|_I$. Take any closed simple word $B$
in $I$. Lemma~\ref{lem:coordinate-product} applied to the
Levi prefix $B\Delta_I^m$ gives
\begin{equation}\label{eq:relative-pairing}
 P^G_\rho(B\Delta^m)=
     \sum_\mu Y_{\rho,\mu}(\mathbf b)\,
                    P^{L_I}_\mu(B\Delta_I^m).
\end{equation}
Here $L_I$ uses $F_I$. The identity holds with weights by
choosing a common split power for the contracted product.
All complete-flag terms are unipotent, by stratification and
\cite[Proposition~3.3.10(i)]{DMR}. Each unipotent $\mu$ is
detected by some $B$ on the right by Lemma~\ref{lem:relative-tests}.
Nonnegativity therefore excludes every nonunipotent $\rho$.

For unipotent $\rho$ put
\[
 L_\mu(h,t)=
     h^{m(D_\mu-D_\rho)}t^{m(k_\mu-k_\rho)/2}
                            Y_{\rho,\mu}(\mathbf b).
\]
Divide \eqref{eq:relative-pairing} by
$h^{mD_\rho}t^{m k_\rho/2}$ and use
Lemma~\ref{lem:relative-tests} on both groups. The ambient
side is a constant combination of the inner functions $f_U$.
Independence of these functions, with $v=-h t^{1/2}$,
now gives
\[
                  \sum_\mu L_\mu(h,t)a_{\mu U}
                    =\text{a constant for each }U .
\]
The substitution embeds the rational function field in $v$
into the two-variable field, so it preserves this independence.
For a nonconstant Laurent monomial let $l_\mu$ be its
coefficient in $L_\mu$. These numbers are nonnegative and
$\sum_\mu l_\mu a_{\mu U}=0$ for every $U$. Multiplying by
$f_U$ and summing shows that the corresponding combination
of normalized inner tests vanishes for every $B$. Each test
has nonnegative Laurent coefficients and each label is detected
by some test. Hence all $l_\mu$ vanish. In particular, this
step allows linear dependences among the unipotent rows.

Each $L_\mu$ is therefore a nonnegative integer. Evaluation
at $h=-1,t=1$ identifies it with the absolute virtual
multiplicity, proving \eqref{eq:relative-half}.
\end{proof}

\begin{example}[A parabolic type moved by Frobenius]
Compare \cite[Example~6.4]{ZDegrees},
\cite[proof of Theorem~1]{HottaMatsui} and
\cite[proof of Lemma~4.7, (4.7) and \S6.1 of the preprint]{ImaiTsushima}.
Take the unitary group in dimension three with simple
reflections $s,t$ interchanged by $\phi$, $I=\{s\}$ and
$\mathbf b=ts$. Thus $\Delta_I\mathbf b=\Delta$ and $m=1$.
The constant-coefficient variety parametrizes planes whose
Hermitian polar line is outside the plane. In the dual
projective plane the omitted curve has equation
$u^{\mathsf t}J u^{(q)}=0$, where $J$ is the antidiagonal
identity matrix. It is smooth of degree $q+1$ by its partial
derivatives. Localization gives the first cohomology of the
curve in compact degree two, of dimension $q(q-1)$ and
weight one, and $K(-2)$ in degree four. Indeed restriction
in degree two from the plane to the curve is multiplication
by $q+1$ on the hyperplane generator. For the inner trivial
label $(D_\mu,k_\mu)=(2,2)$. The ambient labels $(2,1)$
and $(3)$ have pairs $(4,3)$ and $(6,6)$ by the hook formula,
giving exactly these two bidegrees.
\end{example}

\subsection{Two flag varieties of type \texorpdfstring{$A$}{A}}

Suppose now that $G$ is split semisimple, $w_0=-1$, and the
standard subgroup $W_I$ is a product $\prod_r S_{n_r}$ of
type $A$ factors. For the ribbon
$\mathbf c=\Delta_I^{-1}\Delta$ the Levi endomorphism $F_I$
has diagram action $\operatorname{Ad}(w_I)$. We therefore
use the unitary labels on the Levi. Write $\mu=(\mu_r)_r$ for
a tuple of partitions of the $n_r$ and $[\mu]$ for the
corresponding tensor product of Specht characters. Throughout,
the row partitions label the trivial characters. For a
gallery $b$ in $I$, let $P^+_\mu(b)$ and $P^-_\mu(b)$ denote
its multiplicity polynomials for the product of general linear
and the product of general unitary groups respectively.
A unitary factor uses $g\mapsto J(g^{(q)})^{-{\mathsf t}}J^{-1}$
for the antidiagonal identity matrix $J$. On the adjoint
Levi the endomorphism induced by $F_I$ differs from the
standard one by an inner automorphism from the torus.
Lang's theorem on this torus removes the discrepancy by
a conjugation preserving the standard flag.
The flag varieties and their endomorphisms identify with those
for the appropriate adjoint groups, and the unipotent labels
pull back as in Section~\ref{sec:coeff-rotation}. The numbers
$D_\mu,k_\mu$ agree for the two forms. For one partition $\nu$
of $n$ they are given by
\[
 N_\nu=\binom n2,\qquad
 a_\nu=\sum_i(i-1)\nu_i,\qquad A_\nu=N_\nu-a_{\nu^{\mathsf t}},
\]
by the hook formula \cite{LSunitary,DVV}. For a product one
adds the numbers for the factors.

For $\lambda=E(\rho)$ in the principal series let $\vartheta$
be its Weyl group label and set
\[
      b_{\lambda\mu}=
        \langle\operatorname{Res}_{W_I}^W\vartheta,[\mu]\rangle .
\]
Put $b_{\lambda\mu}=0$ for all $\mu$ if $\lambda$ is outside
the principal series. We use the normalized polynomial $P'_\rho$
from the introduction.

\begin{theorem}\label{thm:opposition-branching}
For the relative half twist $\mathbf c$ one has
\[
 Y_{\rho,\mu}(\mathbf c)
       = b_{\lambda\mu}\,h^{D_\rho-D_\mu}t^{(k_\rho-k_\mu)/2}.
\]
For every word $b$ of open and closed positions in $W_I$,
including singular orbit closures with constant coefficients,
\begin{align}
       P^G_\lambda(b)&=\sum_\mu b_{\lambda\mu}P^+_\mu(b),
                  \label{eq:positive-branch}\\
       P'_\rho(b)&=\sum_\mu b_{\lambda\mu}
                 h^{-D_\mu}t^{-k_\mu/2}P^-_\mu(b\Delta_I).
                  \label{eq:negative-branch}
\end{align}
\end{theorem}

\begin{proof}
For $J\subseteq I$ denote by $B_J$ the unrestricted
correspondence within a common parabolic of type $J$.
This is the closed position of its longest element.
Put $b_{\mu J}=\dim[\mu]^{W_J}$, writing the character
also for its module. For the unitary Levi one has
\begin{equation}\label{eq:unitary-test}
            P^-_\mu(B_J\Delta_I)\big|_{h=-1,t=1}
                    =(-1)^{D_\mu}|W_J| b_{\mu J}.
\end{equation}
Indeed, stratification gives the sum of the toral characters
of types $w w_I$ for $w\in W_J$. The formula of
Lusztig and Srinivasan \cite{LSunitary}, in the convention of
\cite[(4.2), (5.5)]{DVV} and with the change of
reference torus in \cite[proof of Theorem~3.3]{BMM}, gives
the coefficient of $\mu$ in that character as
$\epsilon_\mu[\mu](w)$ for a fixed sign $\epsilon_\mu$.
At $w=1$ the coefficient is nonzero. The unitary variety
of $\Delta_I$ has only weight $k_\mu$ on this multiplicity
by \eqref{eq:normalized-test} for the empty word and $m=1$,
since the normalized operator implements the identity and
has constant trace. Thus its only degree is $D_\mu$, fixing
the sign. This also follows from \cite[Lemma~8.2]{ZConcentration}
and \cite[Lemma~7.7]{ZGalleries}. Taking products gives
\eqref{eq:unitary-test}.

The rational partial flags of the split group show that
$P^G_\lambda(B_J)|_{h=-1,t=1}$ is $|W_J|$ times
$\dim\vartheta^{W_J}$, or zero outside the principal series.
In fact the base is a finite set of rational partial flags and
the fibre is the flag variety of the Levi. The stabilizer
acts trivially on the fibre cohomology by connectedness of
the algebraic parabolic. Apply Theorem~\ref{thm:half-pure}
to $B_J$ and rotate the half twist to the end. Substitute
\eqref{eq:relative-half} and \eqref{eq:unitary-test} into
\eqref{eq:relative-pairing}. It applies also to $B_J$ by
Lemma~\ref{lem:coordinate-product}. Cancelling
$(-1)^{D_\rho}|W_J|$ gives
\[
 \sum_\mu Y_{\rho,\mu}(\mathbf c)\big|_{h=t=1}\, b_{\mu J}
                   =\sum_\mu b_{\lambda\mu} b_{\mu J}.
\]
Taking the Young subgroups indexed by tuples of partitions
gives a tensor product of unitriangular Kostka matrices.
Inverting it proves the first assertion.

Now apply Lemma~\ref{lem:coordinate-product} to the prefix
$b\Delta_I$. Its proof allows arbitrary closed positions.
Stratifying by open orbits shows that the inner cohomology
still has only unipotent constituents. Rotation identifies
the two ambient words
$b\Delta$ and $\Delta b$. The first assertion gives
\eqref{eq:negative-branch}. For \eqref{eq:positive-branch}
use the identity outer ribbon. Its cover is the finite set
$\Gamma/U_I^F$ by Lang's theorem. Tensoring with any
unipotent label is ordinary parabolic induction. The
multiplicities are $b_{\lambda\mu}$ by the split Hecke
correspondence and parabolic restriction, or by testing
the permutation modules of the Young subgroups as above.
Indeed their inductions are precisely the permutation
modules of rational partial flags of $G$. No purity of the
prefix is needed in either of these last two arguments.
\end{proof}

\begin{example}
In split type $B_3$ take the permutation subgroup $S_3$
and let $\vartheta$ be inflated from $(2,1)$. In
\eqref{eq:negative-branch} only $\mu=(2,1)$ contributes.
Here $a_\mu=1$, $A_\mu=2$, $D_\mu=4$ and $k_\mu=3$.
Thus the normalized ambient table for any word in these
two letters is the unitary table of $b\Delta_I$ divided by
$h^4 t^{3/2}$. In particular the empty word gives the
constant $2$, the dimension of the Specht module.
\end{example}

\begin{corollary}\label{cor:fixed-length}
For every $L\ge0$ there is an effectively computable finite set
of prime powers outside which
\[
                P^G_{E(\rho)}(b)=P'_\rho(b)
\]
holds simultaneously for all split semisimple groups with
$w_0=-1$, all unipotent $\rho$, and all words of at most $L$
open and closed simple letters whose support is a product of
type $A$ chains. For a fixed group, word and principal series
label $\lambda=E(\rho)$, there are a common generic polynomial
$P_{\rm gen}$ and a finitely supported family of polynomials
$L_{u_0}\in\mathbb Z_{\ge0}[h,t]$ indexed by
$u_0=\pm q^{-1}$ for prime powers $q$, such that
\[
   P^G_\lambda(b)=P_{\rm gen}+(1+h)L_{q^{-1}},\qquad
   P'_\rho(b)=P_{\rm gen}+(1+h)L_{-q^{-1}}.
\]
Both corrections and the exact set of exceptions for these
data are computable.
\end{corollary}
\begin{proof}
We use the parameter theorem \cite[Theorem~7.1 and
Proposition~7.8]{ZGalleries}. In our notation, for a single
chain and a partition $\mu$ it gives bounded finite free
complexes $C_{\mu,j}(b)$ over
\[
  \mathbb Q[u,u^{-1},P_{S_n}(u)^{-1}],\qquad
              P_{S_n}(u)=\sum_{w\in S_n}u^{\ell(w)} ,
\]
in finitely many internal degrees $j$. Their cohomology
in position $p$ gives the coefficient of $h^{p+j}t^{j/2}$
in $P_\mu^+(b)$ at $u=q^{-1}$, and in
$h^{-D_\mu}t^{-k_\mu/2}P_\mu^-(b\Delta_I)$ at $u=-q^{-1}$.
Here $u$ is the inverse of the parameter in the cited theorem,
$j$ is twice its internal degree, and the reversed length
polynomial differs by a Laurent unit. For a product, take
the total tensor complex with internal degrees added, after
inverting the length polynomials of all factors. Indeed
letters in distinct factors commute and the varieties split
as products. Take the sum over $\mu$ with multiplicities
$b_{\lambda\mu}$ by Theorem~\ref{thm:opposition-branching}.

Let $P_{\rm gen}$ be the cohomology polynomial of this sum
over $\mathbb Q(u)$ in the indicated gradings. In each position
$p$ and internal degree $j$ count the nonzero invariant factors
of the outgoing differential that vanish at $u_0$. Count each
such diagonal entry once, regardless of its order of vanishing.
Denote this number by $r_{p,j}(u_0)$.
The ring is a localization of a principal ideal domain. Smith
normal form gives the exact rank loss, and loss of one rank
adds one dimension in each of the two neighbouring positions.
Thus
\[
                  L_{u_0}=\sum_{p,j}r_{p,j}(u_0)h^{p+j}t^{j/2}.
\]
Clearing denominators in the nonzero invariant factors and
taking rational roots of the form $\pm1/q$ gives a finite list.
Testing $L_{q^{-1}}=L_{-q^{-1}}$ on it decides equality.

For the uniform assertion use the actual support. If its
nonempty components have ranks $n_r-1$, then
$\sum_r(n_r-1)\le L$, so $\sum_r n_r\le2L$. There are only
finitely many numbered words on these chains up to relabelling
and only finitely many tuples of partitions to test. Take
the union of the two lists of possible rank losses before
forming the branching sums. This also covers unbounded
ambient rank. The empty word has no rank losses.
\end{proof}

\begin{corollary}[Bounded numbers of runs]\label{cor:runs}
Keep the split hypotheses of Theorem~\ref{thm:opposition-branching}.
Fix $s,r\ge0$. Write a word on the type $A$ chains as
\[
        b(\mathbf n)=b_0 u_1^{n_1} b_1\cdots u_r^{n_r} b_r .
\]
Here the $u_i$ are individual open or closed simple letters, repetitions
are allowed, $n_i\ge0$, and the fixed words $b_i$ contain
in total at most $s$ simple letters, open or closed. Outside a
finite effective set of prime powers depending only on $s,r$,
the half-twist comparison holds simultaneously for all such
words. For either side $P$ of the comparison, with all other
exponents fixed, the sequence $P_n$ in an open run satisfies
\[
 P_{n+2e}-(h^e+(h^2t)^e)P_{n+e}
              +(h^3t)^e P_n=0
\]
beyond a threshold that can be taken uniform in all the
data for these $s,r$. One may take $e=2$, and
$e=1$ for fully open words. In a closed run one has
$P_{n+1}=(1+h^2t)P_n$ for every $n\ge1$. The recurrences
hold also at exceptional field sizes. For a fixed pattern and Weyl
label the exact set of prime powers for which at least one
exponent vector violates the comparison is computable.
\end{corollary}
\begin{proof}
In a nonempty run of closed letters $\bar s$, forget all
intermediate flags. The endpoints lie on one panel and
every forgotten flag is a free point of that panel.
The projection is locally a product of projective lines.
For each forgotten flag pull back an ample line bundle
on the flag variety. Its Chern class has nonzero degree on
the corresponding line and gives, with $1$, the two basis
classes over $K$. The classes are invariant under $\Gamma$
and defined over the split field, so repeated use of the
projective bundle formula gives $(1+h^2t)^{n-1}$. This
applies with or without the initial half twist. Split off
$n=0$ as omission and retain just one letter otherwise.
There are now finitely many patterns with only the open
runs varying.

Apply \cite[Theorem~13.1, Proposition~13.5 and
Corollary~13.6]{ZGalleries} to the two type $A$ expressions
in Theorem~\ref{thm:opposition-branching}. The cochain and
internal variables there are $h$ and $h^2t$ here, since the
bidegree $(p,2e)$ contributes $h^{p+2e}t^e$. The two
specializations are $q,-q$ in that reference. Include all
run letters in the support, even at exponent zero. The
nontrivial chains have at most $2(s+r)$ strands in total.
Thus there are only finitely many patterns and tuples of
partitions. Take the union of their exceptional sets and
the maximum of their thresholds. A single varying exponent
belongs to just one chain. Multiplying by the factors from
the other chains and summing with the fixed branching
multiplicities preserves the recurrence.

Let $K_i$ be the threshold in the $i$th direction.
As in \cite[Corollary~13.3]{ZGalleries}, it suffices to test
$0\le n_i<K_i+2e$ for each open run, and $n_i\in\{0,1\}$
for each closed run. At a fixed prime power
the difference satisfies the same monic recurrence. If it
vanishes on this box, propagate first along the first
coordinate, then the second, and continue through all
coordinates. The thresholds are independent of the other
exponents. Thus the union of the exact exceptional sets
given by Corollary~\ref{cor:fixed-length} on the box is the
required set.
\end{proof}

\begin{corollary}[The least uniform exceptional set]\label{cor:least-exceptions}
For either the bound $L$ in Corollary~\ref{cor:fixed-length}
or the bounds $s,r$ in Corollary~\ref{cor:runs}, the smallest
exceptional set valid for all the stated ambient groups and
labels is computable. Each of its members is witnessed in
a split product of groups of type $B$, of total rank at most
$2L$ or $2(s+r)$, respectively.
\end{corollary}
\begin{proof}
For each support pattern and tuple $\mu$ of partitions test
the two individual expressions for $\mu$ in
\eqref{eq:positive-branch} and \eqref{eq:negative-branch}.
Use the finite box just proved in the case of runs.
Take the union of the sets where the two values differ.
This is sufficient by the branching formulas, which use
the same coefficients on both sides. For necessity write
the nontrivial chain groups as $S_{n_j}$. In the product
of split groups of types $B_{n_j}$ take the standard
permutation parabolics. Inflate $\bigotimes_j[\mu_j]$
along the quotient forgetting the signs. Its restriction
to the permutation subgroup is exactly that tensor product.
Use this principal label for $\lambda$ and take
$\rho=E^{-1}(\lambda)$. The two branching sums now each
have just the desired term with coefficient one. The
support bounds give the ranks asserted. Empty support
contributes no exceptions.
\end{proof}

\begin{example}
For two disconnected nodes $i,k$ the word
$s_i^a\bar s_k$ has a particularly simple comparison.
On the $i$-factor the row and column partitions of size
two give $h^{2a}t^a$ and $h^a$, respectively. For example,
these follow from Theorem~\ref{thm:relative-half} applied
to the $a$th power of the rank-one half twist if $a>0$,
and from rational flags if $a=0$. On the $k$-factor only
the row partition contributes and gives $1+h^2t$. If
$b_+,b_-$ are the branching multiplicities for the two
choices on $i$ and the row on $k$, both sides equal
\[
               (1+h^2t)(b_+h^{2a}t^a+b_-h^a).
\]
Indeed on the second side the $i$-factor is computed
from the power $s_i^{a+1}$ by dividing by the monomial for
$s_i$. For $k$ the projection of $X(\bar s_k s_k)$ to the
first flag has affine-line fibres, since the next flag
avoids the Frobenius image of the first. This gives
$h^2t(1+h^2t)$ before normalization. Thus the recurrence
with $e=1$ holds from $a=0$ even in the presence of a
closed letter. Repeating $\bar s_k$ a positive number $c$
of times replaces the factor $1+h^2t$ by $(1+h^2t)^c$.
\end{example}

\section{The multiplicity functor on a split Levi of type \texorpdfstring{$A$}{A}}
\label{sec:recognition}

A comparison on pure objects determines the dimensions of the
terms of a gallery complex. Its differentials also matter. We
will compute the differentials on a particular principal series
multiplicity space. The argument uses the type $A$ trace of
\cite[Lemmas~7.3--7.5 and~7.7]{ZGalleries} and the reduction to the unit of
\cite[\S8]{GHW}. We include the details of the reduction,
since the direction of the twist will determine which
multiplicity increases.

\subsection{A test using the diagonal object}

Let $n=2m$ with $m\ge 2$. Use the graded ring
$R=K[x_1,\ldots,x_n]$, with $\deg x_i=2$, and let $s_i$
interchange $i,i+1$. Consider the category of graded
Soergel bimodules generated by the unit $\mathbf1=R$ and
\[
 B_i=R\otimes_{R^{s_i}}R,\qquad
 B_I=R\otimes_{R^{W_I}}R\quad(I\subseteq\{s_1,\ldots,s_{n-1}\}).
\]
Use tensor products over $R$ and allow images of degree-zero
idempotents, finite direct sums and even grading shifts.
A shift $\langle d\rangle$ raises degrees
by $d$. The parabolic bimodules already occur as summands of
products of the $B_i$. Morphisms include all homogeneous bimodule
maps, with no sign in tensor interchange.
For $\tau\in K^\times$ of infinite order let $D_\tau$ be
identity on lists of generators and act by $\tau^{d/2}$ on a
map of degree $d$.

A twisted trace functor here means a graded $K$-linear additive
functor $U$ to graded $K$-vector spaces, taking degree-$d$ arrows
to degree-$d$ maps, with natural degree-zero isomorphisms
\[
              U(A X)\xrightarrow{\ \sigma_{A,X}\ }
                   U(D_\tau X\, A).
\]
The isomorphism is the identity for $X=\mathbf1$, and moving
$X Y$ is moving $Y$ and then $X$. On shifts of the moving
variable, naturality with the homogeneous identification
multiplies the rotation by $\tau^{d/2}$ for a shift by $d$.
We use all the conditions on homogeneous maps.

\begin{lemma}\label{lem:unit-test}
Suppose $U(\mathbf1)$ is concentrated in degree zero and
\[
 \dim U(\mathbf1)=\frac1{m+1}\binom{2m}{m},\qquad
 U(B_{\{s_1,s_2\}})=0,\qquad
 U(B_{\{s_1,s_3,\ldots,s_{n-1}\}})\ne0 .
\]
Then the graded functor on bimodules and all their maps is
determined up to isomorphism by these conditions and $\tau$.
\end{lemma}

\begin{proof}
We explain the horizontal presentation. Represent a map from
$A$ to $B$ by a pair $[X,f]$ with
$f:A X\to D_\tau X\, B$, linearly in $f$. Impose the relation
\[
  [X,g(1_A\otimes u)]=[Y,(D_\tau u\otimes1_B)g]
\]
for $u:X\to Y$, $g:A Y\to D_\tau X\,B$.
Compose representatives by placing their auxiliary objects $X$
in order, using tensor interchange. Each $U$ acts on these maps.
Indeed, using a dual $X^\vee$, insert $X X^\vee$ on the right
of $A$, apply $f$ to $A X$, move $X^\vee$ to the left by
$\sigma$, and evaluate $D_\tau(X^\vee X)$. Choose duals with
degree-zero evaluation and coevaluation. They exist by the
graded Frobenius extension $R^{W_I}\subset R$, with trace
the longest divided difference $\partial_I$ of degree
$-2\ell(w_I)$, and extend to products and summands.
The perfect pairing follows, for example, from the coinvariant
ring basis and Poincar\'e duality on the partial product of
complete flags. In the free homogeneous basis the determinant
has degree zero and specializes to a unit at the origin.
Moving $u$ through coevaluation gives its dual on $X^\vee$,
and naturality of $\sigma$ moves this dual into the evaluation
with $D_\tau$ applied. This is the displayed relation. The
tensor product dual in reverse order and the product rule for
$\sigma$ give compatibility with composition. Ordinary maps
act as before. On an unshifted list $X$ the inverse rotation
$\sigma_{A,X}^{-1}:U(X A)\to U(A X)$ is the action of
$[X,1_{X A X}]$. Indeed, composing this action with
$\sigma_{A,X}$ rotates $X X^\vee$ after insertion, by
naturality with evaluation. Naturality with coevaluation
and the triangle identity give the identity of $U(X A)$.
For duality maps
$\eta:\mathbf1\to Y X$ and $\varepsilon:X Y\to\mathbf1$
of degree zero an inverse is
$[Y,(D_\tau\eta\otimes1_A)(1_A\otimes\varepsilon)]$.
Slide $\eta$ in one composite and $\varepsilon$ in the other
and use the triangle identities.

The endomorphisms of $\mathbf1$ in the presentation have
degree zero only. Indeed the relation with $g=1$ gives
$[X,f]=\tau^{d/2}[X,f]$ for an endomorphism of degree $d$.
In degree zero a shift of the auxiliary by $d$ multiplies
its identity class by $\tau^{-d/2}$. Inserting summand
inclusions and projections shows that the classes of the
indecomposable identities span, one per permutation.
Here we use the Soergel character theorem
\cite{Soergel,EW,EWHodge}, including scalar degree-zero
endomorphisms of indecomposables. To see independence, take
the trace of the diagonal entries at a specified indecomposable,
weighted by $\tau^{-d/2}$ on a copy shifted up by $d$.
A nonzero scalar composite of two opposite homogeneous arrows
between indecomposables forces an isomorphism up to shift.
The two scalar returns are then equal and the ratio of the
weights is exactly the factor in the relation. Thus these
functionals descend, proving independence. Multiplication is
the split Grothendieck ring with the indicated shift rule,
up to reversing products, which is corrected by $w\mapsto w^{-1}$.
In particular this algebra is the Hecke algebra of $S_n$ with
\[
   (T_i+1)(T_i-\tau^{-1})=0,\qquad
   [B_I,1]\longmapsto p_I=\sum_{w\in W_I}T_w .
\]
The normalization follows from the unshifted character of the
smooth parabolic correspondence.

For completeness let $C=B_I$, and take dual homogeneous bases
$a_i,b_i$ for $\partial_I$ with $d_i=\deg a_i$.
Set $P=\sum_i\tau^{-d_i/2}=\sum_{w\in W_I}\tau^{-\ell(w)}$,
which is nonzero. The maps
\[
 L_i(r\otimes s)=r\otimes a_i\otimes s,\qquad
 P_i(r\otimes v\otimes s)=r\partial_I(b_i v)\otimes s
\]
split $CC$ as a sum of shifts of $C$.
Set $u_i=[C,L_i]$, $v_i=[C,P_i]$ from the unit to $C$ and
back. Then
\[
 v_i u_j=\delta_{ij}\tau^{-d_j/2}p_I,\qquad
 u_j v_i=P[C,L_jP_i].
\]
For the first equality slide $L_j$ in the class
$[CC,L_jP_i]$. For the second split the auxiliary $CC$ using
$L_k,P_k$. The $k$th component after sliding $P_k$ has
coefficient $\tau^{-d_k/2}$ and ordinary map
\[
   (P_k\otimes1)(1\otimes L_j)(P_i\otimes1)(1\otimes L_k)
          =L_jP_i .
\]
Thus $\sum_i u_i v_i$ is $P$ times an invertible rotation.
These formulas give
\begin{equation}\label{eq:unit-summands}
               C\simeq\bigoplus_i
                 (\mathbf1,p_I/P)\langle d_i\rangle
\end{equation}
after splitting idempotents. Indeed let $U'$ be the row
$(u_i)$ and $V'$ the column with entries
$\tau^{d_i/2}v_i/P$. Invertibility of $\sum_i u_i v_i$
makes $U'$ a split epimorphism and $V'$ a split monomorphism.
Since $V'U'=\operatorname{diag}(p_I/P)$ is idempotent,
$V'(U'V'-1)U'=0$. Hence $U'V'=1$ and $U'$ factors through
the indicated summands with inverse $V'$.

Every product is a retract of a sum of shifts of the unit in
this presentation. Here are the reduction steps. In ordinary
bimodules use indecomposable summands of reduced expressions
obtained by inserting the last strand. This leaves at most one
letter $n-1$. Rotate to put it last. Repeat on the remaining
block, moving the letters following $n-2$ there past $n-1$
and around the trace. Iteration reduces to subwords of
$1,2,\ldots,n-1$, interpreted as indices. In a consecutive
block on $l$ strands begin with $C_k B_k\cdots B_{l-1}$,
where $C_k$ is the longest parabolic bimodule on the first
$k$ strands and $k=1$ initially. Insert a second $C_k$ by
the ordinary splitting of $C_k C_k$ and rotate one to get
$C_k B_k C_k B_{k+1}\cdots B_{l-1}$. Its first three factors
split into shifts of $C_{k+1}$ and $C_k$. In fact, writing
$p_k,P_k^W$ for the parabolic sum and length polynomial at
variable $u$, the double-coset identity is
\[
    p_k(1+T_k)p_k=P_{k-1}^W p_{k+1}
                          +(P_k^W-P_{k-1}^W)p_k .
\]
For $p_k T_k p_k$ take minimal coset representatives for
$S_k/S_{k-1}$ on the left of $s_k$. The remaining factor
$S_{k-1}$ commutes with $s_k$, and the products with $S_k$
on the right run length-additively through
$S_{k+1}\setminus S_k$. This proves the identity. The
character theorem gives the splitting before specialization.
It either increases $k$ or leaves a disjoint shorter block.
Other disjoint blocks commute with the operations. Thus we
reach disjoint parabolics and use \eqref{eq:unit-summands}.

It follows that $U$ is determined by its graded module at
$\mathbf1$. Explicitly, evaluate horizontal maps out of
$\mathbf1$ on $U(\mathbf1)$ and tensor over the endomorphism
algebra of $\mathbf1$. This is an isomorphism at the unit
and therefore on every retract just constructed.
The Hecke algebra is split semisimple and $p_I/P$ tests
trivial parabolic summands. By deformation and Young's rule
\cite{MathasHecke}, the first vanishing in the lemma excludes
every partition having a row of length at least three.
The nonvanishing forces a partition dominating $(2^m)$.
Together these force a copy of $(2^m)$, whose hook dimension
is the stated Catalan number. It accounts for the whole module
in degree zero, proving the lemma.
\end{proof}

\subsection{The two geometric functors}

Take $G$ split semisimple of type $B_n$ or $D_n$ with $n=2m$ and
$F$ the split Frobenius of cardinality $q$. In both cases
$w_0=-1$. Use the standard coordinates in which the subgroup
of permutations is a parabolic $S_n$ and
$W\to S_n$ forgets the signs. Let $\lambda$ be the unipotent
principal series character labelled by the inflation of the
Specht module $(2^m)$, with the trivial Weyl character
corresponding to the trivial principal series character.
Set $\rho=E^{-1}(\lambda)$. The positive lift of $w_0$ is
still denoted by $\Delta$.

Use the unshifted convolution $\diamond$ obtained by omitting
$[-N]$ from $\odot$. Let $D_0=D(\Delta)[-2N]$ and realize $B_I$
by the unshifted constant kernel on pairs of flags defining
the same parabolic of type $I$. Define the graded functors
\[
 U_+^j(C)=T_\lambda^j(C),\qquad
 U_-^j(C)=T_\rho^{j+N+r_\rho}(D_0\diamond C).
\]
These definitions also make sense geometrically without a
Weil structure. For pure products of the $B_i$ the two
dimensions agree degree by degree by
Theorem~\ref{thm:half-pure}, and their respective weights
in degree $j$ are $j$ and $j+k_\rho$.

\begin{proposition}\label{prop:two-rotations}
The functors $U_+$ and $U_-$ satisfy Lemma~\ref{lem:unit-test}
at $\tau=q$ and $\tau=-q$, respectively.
\end{proposition}
\begin{proof}
First we justify the use of all bimodule maps. In the geometric
category the equivariant hypercohomology of the elementary
correspondences and their products is the indicated tensor
product of bimodules by the flag bundle formula, with the
action of the polynomial ring at each flag by the first Chern
classes. Cohomological degree equals the displayed internal
degree. Multiplication $B_i\to R$ is restriction to the
diagonal. Full faithfulness is the equivariant Soergel
realization \cite[Propositions~3.1.6, 3.2.1, 3.2.3 and 3.2.5]{BY}.
Here one fixes the first flag. The simple kernels are shifted
intersection complexes, and the Bott--Samelson products in this
model have the required very pure restrictions. More explicitly
their even Tate stalks follow by partitioning the preceding
flags in a panel into a point and an affine line, and their
costalks by duality. The same realization applies to the whole
ambient group. Since $X^*(T)\otimes K$ is the signed permutation
space, its polynomial ring restricted to the Levi is precisely
$R$, including its one fixed direction in degree two.

On the unit the first functor is the multiplicity in the
permutation module of the rational flags, in degree zero.
Its dimension is the dimension of the Weyl label.
For $B_I$ the common partial flag is rational. The fibre over
it is the complete flag variety of the Levi. The rational
stabilizer acts trivially on the fibre cohomology by
connectedness of the algebraic parabolic. Hence the dimension
is $|W_I|$ times the multiplicity in the rational parabolic
permutation module. The latter equals the dimension of
$W_I$-invariants of the Weyl label by the split Iwahori--Hecke
correspondence and deformation \cite{DMbook,GeckMalle}.
The hook formula gives the dimension
$\binom{2m}{m}/(m+1)$ of $[2^m]$.
For an adjacent pair of simple generators the Young subgroup
has a part of size three, so its invariant space is zero.
For $m$ disjoint pairs the corresponding shape is $(2^m)$
itself, and the invariant space has dimension one. This gives
all three unit tests. The dimensions for $U_-$ follow by purity and
the half-twist comparison.

For the rotations, on a product of two kernels $A X$ write
the integral with flags $B,C$ and factors evaluated at
$(B,C)$ and $(C,F(B))$. Substituting
$(B,C)=(C',F(B'))$ gives a universal homeomorphism and yields
the natural rotation to $F^*X\, A$, as in
\cite[Proposition~2.4]{BDR}. The same substitution on three
flags gives the product law. This applies to equivariant maps
and to shifts, with even degrees on the moving bimodule
arrows. Frobenius pullback acts on first Chern classes by $q$.
All cohomology of the equivariant chain is generated by
these classes, so on a map of degree $d$ the induced
automorphism is $q^{d/2}$.

For $U_-$ the substitution first puts $F^*X$ to the left
of $D_0$. To move it to the right apply conjugation
\[
                    \Omega(M)=D_0^{-1}\diamond M\diamond D_0 .
\]
We recall the sign in this conjugation
\cite[Theorem~3.26 and Remark~3.27]{EHcentral}.
The two products $D_0\diamond B_i$ and $B_i\diamond D_0$
are supported on pairs with opposite partial flags of type
$\{s_i\}$. On this locus the intermediate flag in either
product ranges over a big cell of the rank-one flag variety.
Thus the two products are isomorphic, with the same affine
shift and Tate twist. For the constant kernel
$B_S$ on the entire ambient pair of flags
one uses the big cell of the complete flag variety instead.
Identify $\Omega(B_i)$ with $B_i$, and likewise for $B_S$,
normalizing to preserve the degree-zero restriction to
the diagonal. Each such restriction spans a one-dimensional
map space. Use the product identifications on lists.

On the polynomial ring of the unit, conjugation is $w_0$,
by the two endpoint actions on the open orbit. It acts by
$-1$ on the linear forms. On
$\operatorname{Hom}^*(B_S,B_{i_1}\cdots B_{i_l})$ the
degree-zero unit class is fixed, since its composite with
all diagonal restrictions is the restriction of $B_S$.
This Hom is equivariant cohomology, generated from this
class by linear forms at the flags. They are the actions of
endomorphisms of the unit at the respective positions of the
product. Conjugation therefore acts by $(-1)^{d/2}$ in
degree $d$. Testing a homogeneous map on these spaces and
using faithfulness proves the same assertion on all maps.
Since conjugation is monoidal, the product rule for rotations
is preserved. Composing with $F^*$ gives exactly $D_{-q}$.

The scalar computations were on unshifted lists. On a list
shifted by $a$, multiply the shifted identification for $F^*$
by $q^{a/2}$ and the one for $\Omega$ by $(-1)^{a/2}$.
An underlying degree-$d$ map with source and target shifted
up by $a$ and $b$ then acquires the scalar
$\tau^{(d+b-a)/2}$, as required by its shifted degree.
These identifications pass to degree-zero retracts.
\end{proof}

\begin{remark}[The direction of rotation]\label{rem:orientation}
Let $X_L,X_R$ be the two Chern class actions of the same
character of the torus, at the initial and final flags of the
moving word. For the split gallery $X_R=qX_L$. In the other
gallery write $B,C$ for the two ends of the initial half twist.
On the open orbit of opposite flags the two actions are
related by $w_0$, since the stabilizer of the standard
opposite pair is the torus with its two identifications
differing by $w_0$. Thus $X_C=-X_B$, whereas $X_R=qX_B$.
The moving word has $X_L=X_C$, so $X_R=-qX_L$.
These are exactly the two signs in the rotation. The Chern
class actions may vanish on a multiplicity space. It is the
natural rotation on the maps above that determines the
parameter.
\end{remark}

\subsection{The cube for open and closed letters}

From now on write $i$ for the open simple position $s_i$
and $\bar i$ for its closure, so that equality of the
neighbouring flags is allowed at $\bar i$. A word $b$ in
these symbols lies in the completed positive braid monoid
of \cite[\S2.1.2]{DMR}. Put
\[
 P_\xi(b)=\sum_{i,j} h^i t^{j/2}
       \dim\operatorname{Hom}_\Gamma
       \bigl(\xi,\operatorname{Gr}^W_j H_c^i(X(b),K)\bigr),
 \qquad
 P'_\rho(b)=h^{-N-r_\rho}t^{-k_\rho/2}P_\rho(\Delta b).
\]
In this notation the proposed equality is
$P_\lambda(b)=P'_\rho(b)$. To compute them use a tensor cube
$C(b)$, with $B_i\to\mathbf1$ in cochain positions zero and one
for $i$ and $B_i$ in position zero for $\bar i$.
The arrows are multiplication, with the usual cube signs.
For all $j,p$ one has
\begin{equation}\label{eq:cut-cube}
 \begin{aligned}
 [h^{p+j}t^{j/2}]P_\lambda(b)&=\dim H^p(U_+^j C(b)),\\
 [h^{p+j}t^{j/2}]P'_\rho(b)&=\dim H^p(U_-^j C(b)).
 \end{aligned}
\end{equation}
Indeed the localization sequence of the diagonal in each
panel gives exactly this resolution of the constant sheaf
extended by zero from the open position. Compact pushforward
and the filtration by cube position give the two first pages.
The terms in row $j$ have weight $j$ or $j+k_\rho$ respectively
by Proposition~\ref{prop:two-rotations} and the pure comparison.
All differentials after the first change the row and therefore
vanish. Taking the weight-graded dimensions gives
\eqref{eq:cut-cube}. In particular the maps on a fixed row
must be computed at the indicated value of $\tau$.

\section{A calculation with planar matchings}\label{sec:planar}

We construct the two functors of Proposition~\ref{prop:two-rotations}
in a form in which one can cut a diagram at two strands. We
will use only ordinary quotients of bimodules. The construction
is related to the quantum trace of
Beliakova, Putyra and Wehrli \cite{BPW}.

\subsection{The arc algebra and the grading}

Let $D$ be a planar matching with $2a$ upper ends and $2b$
lower ends, allowing disjoint circles. In a product $D E$ put
$D$ above $E$. Let $U_i$ denote the diagram on $n$ strands
with a pair at $i,i+1$ at the top and at the bottom and all
other strands vertical. The identity diagram consists of the
vertical strands alone.

Use Khovanov's arc algebra $H_b$ and bimodules
\cite[\S2, in particular Theorem~1 and Propositions~5--7, 9]{KhTangles}.
We spell out the conventions. Write
\[
 R_0=K[X]/(X^2),\qquad |1|=-1,\qquad |X|=1 .
\]
A circle gives this graded space. A merging saddle is
multiplication, and a splitting saddle is
\[
       1\longmapsto 1\otimes X+X\otimes1,\qquad
       X\longmapsto X\otimes X .
\]
A birth inserts $1$, a death extracts the coefficient of $X$,
and a dot is multiplication by $X$. In particular a saddle has
degree one and a dot has degree two. These are internal degrees,
without signs in the interchange rule. The sphere with no
dots is zero and that with one dot is one. Cutting a neck
gives the sum of the two surfaces with a dot on either new
disk. This follows from the displayed coproduct.

The $(H_a,H_b)$-bimodule $M(D)$ has one component for each
choice of noncrossing pairings of the upper and lower ends.
Close $D$ by those pairings and take a tensor factor $R_0$
for each circle, raising the grading by $b$. For the identity
diagram on $2b$ ends this gives the algebra $H_b$, with product
zero at unmatched intermediate pairings and otherwise given by
the $b$ saddles gluing the matching pairings. The same operations
give the two module actions. In particular
\[
 M(D E)\simeq M(D)\otimes_{H_b}M(E)
\]
when the common boundary has $2b$ ends. This is the gluing
theorem cited above and is natural for cobordisms. Dots are
compatible with gluing by the Frobenius identities.
The algebra $H_b$ is nonnegatively graded. Its degree-zero
basis consists of the idempotents $e_c$ of the pairings $c$,
since the maximum number $b$ of circles in the closure of the
identity is attained precisely at equal pairings.

\begin{lemma}\label{lem:surface-action}
There is a graded monoidal functor on the type $A$ bimodules of
Section~\ref{sec:recognition} taking $B_i$ to
$M(U_i)\langle1\rangle$ and multiplication $B_i\to\mathbf1$
to a nonzero scalar times the saddle $U_i\to 1$.
\end{lemma}
\begin{proof}
Use the presentation of Elias
\cite[Theorem~2.23, Claim~3.1 and \S3.2]{EliasTL}.
Temporarily allow odd shifts and take the normalized colours $B_i\langle-1\rangle$.
Choose $c_i$ with $c_i^2=\epsilon_i=(-1)^i$.
Send a single colour to $U_i$, either orientation of the
univalent vertex to $c_i$ times the corresponding saddle,
and a trivalent vertex to $c_i^{-1}$ times birth or death of
the middle circle between two copies of $U_i$.
Distant crossings are interchanges of disjoint pieces.
Send the six-valent vertex to zero.

Here are the local checks, in the numbering of \cite{EliasTL}.
Bending a strand uses a saddle and a birth or death, so the
two scalar factors cancel. The triangles and cyclic rotations
are the elementary cancellations of a saddle with an extremum.
For (2.13) the two composites are the same disjoint birth and
death, (2.14) cancels a saddle and an extremum, and (2.15)
has an undotted sphere. Let $x'_j$ stand for an ordinary dot
on strand $j$. A double dot of colour $i$ acts by
$\epsilon_i(x'_i+x'_{i+1})$ by neck cutting. On the two arcs
of $U_i$ write $x_T,x_B$ for the upper and lower dots.
The broken colour acts by $\epsilon_i(x_T+x_B)$, giving
(2.16).

To specify the polynomial convention, colour $i$ has root
$\alpha_i=x_i-x_{i+1}$, normalized bimodule
$B_i\langle-1\rangle$, and univalent map $c_i$ times a
saddle. Thus the composite on the unit is the root and the
broken strand on colour $i$ is the endomorphism $b_i$ given
by $\epsilon_i(x_T+x_B)$. For polynomial actions on the two
sides of this colour, the sliding relation is
\[
 L(f)-R(s_i f)=L(\partial_i f)b_i,\qquad
      \partial_i f=\frac{f-s_i f}{\alpha_i}.
\]
In the surface realization use $x_j\mapsto(-1)^j x'_j$.
For $x_i$ the left side is $\epsilon_i(x_T+x_B)$ and for
$x_{i+1}$ it is its negative. For the other variables it
vanishes. A dot slides along the saddle, hence
$L(g)b_i=R(g)b_i$, and
$\partial_i(fg)=f\partial_i g+(\partial_i f)s_i g$
proves the formula on all polynomials. In particular
$\partial_i\alpha_i=2$ and $\partial_i\alpha_j=-1$ for
adjacent colours.

For (2.26) the difference of the neighbouring
double-dot actions on the two sides is
\[
        -\epsilon_i(x_T-x_B)
                  =\epsilon_i(2x_B-x_T-x_B),
\]
as required. The distant relations are disjoint isotopies.
After killing the six-valent vertex the remaining relation
is (3.5). For $|i-j|=1$ it compares the two maps
$U_i U_j\to U_j U_i$ through $U_i$ and $U_j$.
On the three affected strands both surfaces are a disk.
Indeed the two boundary matchings together make one circle,
and the three initial rectangles with two bands have Euler
characteristic one. The two coefficients are
$\epsilon_j$ and $\epsilon_i$, so the maps sum to zero.
These identities hold after applying the surface functor,
where the description by the abstract surfaces suffices.

The presentation with variables $x_i-x_{i+1}$ uses the
reflection representation. Adjoining the independent invariant
$\sum_i x_i$ extends the bimodule Hom spaces by scalar extension,
since the original bimodules are finitely presented. Send this
extra variable to zero. Equivalently the action on the identity
is $x_j\mapsto(-1)^j x'_j$. This gives the specified adjacent
differences, and the sum acts by zero. On each pairing idempotent
each arc joins ends of opposite parity and the two dot actions
on that arc agree. Finally undo the colour shift. The
degree of every unshifted map is then its actual bimodule
degree on the shifted arc modules, in particular zero for the
deletion map. The functor extends to sums and retracts.
\end{proof}

\subsection{The twisted quotient}

Put $z=\tau^{-1}$, and choose $\eta$ with $\eta^2=z$.
For a graded $(H_a,H_a)$-bimodule $M$ use the vector space
\[
 \mathcal Q_a(M)=M/\langle u m-\eta^{|u|}m u
             : u\in H_a,\ m\in M\ \text{homogeneous}\rangle .
\]
For $A$ an $(H_a,H_b)$-bimodule and $B$ an
$(H_b,H_a)$-bimodule there is a rotation
\begin{equation}\label{eq:cut-rotate}
 \mathcal Q_a(A\otimes_{H_b} B)\longrightarrow
 \mathcal Q_b(B\otimes_{H_a} A),\qquad
 [a'\otimes b']\longmapsto\eta^{-|b'|}[b'\otimes a'] .
\end{equation}
For $u\in H_b$, moving $u$ from $a'u$ to $u b'$ multiplies
the coefficient by $\eta^{-|u|}$ and the rotated class by
$\eta^{|u|}$. The defining relation at $H_a$ is respected
by the tensor relation on the target. The inverse sends the
displayed target class without its coefficient back with
coefficient $\eta^{|b'|}$. A map on the moving factor of
degree $d$ produces the multiplier
$\eta^{-d}=\tau^{d/2}$ for even $d$. The product law is
additivity of the degrees. Thus for $a=b=m$ this is the
twisted trace structure used in Lemma~\ref{lem:unit-test}.

\begin{proposition}\label{prop:arc-test}
Apply Lemma~\ref{lem:surface-action} to each term of $C(b)$
and take $\mathcal Q_m$. The resulting graded complex is
isomorphic to $U_+ C(b)$ for $z=q^{-1}$ and to $U_- C(b)$ for
$z=-q^{-1}$. The nonzero scalar factors on the individual
saddles may all be taken to be one.
\end{proposition}
\begin{proof}
At the identity $M=H_m$, the relation with $m=1_{H_m}$
in the definition of the quotient kills every element of
positive degree because $\eta$ has infinite order.
Degree zero retains precisely the independent pairing
idempotents. Their number is the Catalan number.

For $|i-j|=1$ the ordinary splitting
\[
          B_i B_j B_i\simeq B_{\{s_i,s_j\}}
                                   \oplus B_i\langle2\rangle
\]
follows by the rank-two Hecke calculation or the character
theorem. The matching $U_i U_j U_i$ is isotopic to $U_i$
without any extra circle. The second summand already accounts
for its entire graded dimension upon applying the surface
functor, so the first has zero image.
For $I=\{s_1,s_3,\ldots,s_{n-1}\}$ the product of the
turnbacks has the consecutive-pair matching $c$ on both
boundaries. Cutting at zero through strands gives the modules
$H_m e_c\langle-m\rangle$ and $e_c H_m$ on the two sides.
The $m$ colour shifts cancel the shift $-m$, so the bimodule is
$H_m e_c\otimes_K e_c H_m$. By \eqref{eq:cut-rotate}, using
$H_0=K$, its quotient is $e_c H_m e_c$, of dimension $2^m$.
The unit test and Proposition~\ref{prop:two-rotations}
identify the graded functors on all ordinary arrows.
Finally the scalar of each deletion depends only on its own
letter. Rescale a cube vertex by the reciprocal product of
the scalars of the deleted positions, which removes the
scalars on all edges at once.
\end{proof}

\begin{remark}[Comparison with the parameter complexes]\label{rem:parameter-arc}
There is a second way to obtain the two specializations in
Proposition~\ref{prop:arc-test}, using only the type $A$ trace
after Theorem~\ref{thm:opposition-branching}. It also specifies
the reciprocal in the parameter. Let $V$ be the functor from
the surface construction followed by $\mathcal Q_m$, and put
$\mu=(2^m)$. Write $\tau$ for the parameter called $t$ in
\cite[\S7]{ZGalleries}. At either $\tau=q$ or $\tau=-q$ the
length polynomial of $S_n$ is nonzero. In the grading of that
reference our maps of degree $2a$ have degree $a$. Formula
\eqref{eq:cut-rotate} multiplies a moving map of this degree by
$\eta^{-2a}=\tau^a$, so $V$ acts on the category
$\mathcal T_\tau$ of \cite[Lemma~7.3]{ZGalleries}.

By \cite[Lemmas~7.4--7.5]{ZGalleries} the module at the unit
has Hecke parameter $\tau^{-1}$ and the dimension of its
parabolic invariants is $\dim V(B_I)/|W_I|$. Thus the two
parabolic calculations in the preceding proof and Young's rule
identify it with the Specht module of shape $\mu$, in degree
zero. Indeed a row of length three is excluded, dominance of
$(2^m)$ is required for at least one summand, and the dimension
of that summand exhausts the Catalan dimension. Consequently
\cite[(7.3) and (7.6)]{ZGalleries} identify the complexes
\[
     V^{2a} C(b)\simeq C_{\mu,a}(b)\big|_{t=\tau}
                        \otimes_{\mathbb Q} K
\]
naturally for every deletion. By \cite[Theorem~7.1]{ZGalleries}
these give the split and normalized unitary terms of
\eqref{eq:positive-branch} and \eqref{eq:negative-branch}.
For the inflated label the restriction has just the single
summand $\mu$. This recovers both rows of \eqref{eq:cut-cube}
with $z=q^{-1}$ and $z=-q^{-1}$, respectively.
\end{remark}

\begin{example}
On four strands there are two noncrossing pairings. Thus
the unit test starts with dimension two, the space of shape
$(2,2)$. The word $\bar1\,\bar3$ has one pair of cups
at each of the two positions on either side. The corner
$e_c H_2 e_c$ has dimensions $1,2,1$ in degrees $0,2,4$,
in agreement with the flag fibre
$\mathbb P^1\times\mathbb P^1$. The case of a cut at two
strands retains a further relation, which is responsible for
the difference below.
\end{example}

\section{Failure of the half-twist formula on the completed monoid}
\label{sec:counter}

We now take $G$ split semisimple of type $D_8$ or $B_8$ and the permutation
parabolic $A_7$ of Section~\ref{sec:recognition}.
For the label $\lambda$ inflated from $(2^4)$ in the principal
series and $\rho=E^{-1}(\lambda)$, consider the word
\begin{equation}\label{eq:counter-word}
 b=(4\,5\,6)^4\,4\,5\,
    \bar3\,\bar4\,\bar5\,\bar6\,\bar7\,
    \bar2\,\bar3\,\bar4\,
    \bar1\,\bar2\,\bar3 .
\end{equation}

\begin{theorem}\label{thm:counter}
For every prime power $q>1$ and each $i=27,28$ one has
\[
 [h^i t^{11}]P_\lambda(b)=
 \begin{cases}
 1 & q=3,\\
 0 & q\ne3,
 \end{cases}
 \qquad
 [h^i t^{11}]P'_\rho(b)=0 .
\]
In particular Conjecture~3.3.26 of \cite{DMR} fails for the
completed positive braid monoid.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:arc-test} the two evaluations use
$z=q^{-1}$ and $z=-q^{-1}$. In either case the open letters
give the complexes $[U_i\to1]$, in positions zero and one,
and the closed letters give $U_i$ in position zero. We keep
track of the extra grading shift on each $U_i$.

\smallskip
\noindent\emph{Cutting at two strands.}
Stack the eleven closed letters from top to bottom. The
resulting matching $C$ has the following connections.
\[
\begin{array}{ll}
 \text{upper pairs}& (1,6),(2,5),(3,4),\\
 \text{lower pairs}& (2,5),(3,4),(7,8),\\
 \text{upper to lower}& 7\mapsto1,\quad 8\mapsto6 .
\end{array}
\]
For instance one can start at the identity and prepend the
indices $3,2,1,4,3,2,7,6,5,4,3$ in that order. At index $i$
pair the upper ends $i,i+1$ and join their former partners.
At none of these steps were the two ends already paired,
so no extra circle is created.

Write $C=M L$ by cutting the two through strands, with $M$
having eight upper ends and two lower ends. Denote the open
part by $D$. Rotation \eqref{eq:cut-rotate} sends the
quotient for $D M L$ to that for $L D M$ over $H_1$.
The moving factor $L$ is fixed throughout the cube.
Consequently the rotation respects all differentials,
including the relative coefficients of the two dots.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.82cm,y=.8cm,line width=.8pt,
    wire/.style={line cap=round,line join=round},
    smallnum/.style={font=\scriptsize,text=ink}]
\begin{scope}[wire]
 \foreach \i in {1,...,8}{
   \node[smallnum,above] at (\i,4.6) {\i};
   \node[smallnum,below] at (\i,0) {\i};}
 \draw (1,4.6) .. controls (1,2.48) and (6,2.48) .. (6,4.6);
 \draw (2,4.6) .. controls (2,3.25) and (5,3.25) .. (5,4.6);
 \draw (3,4.6) .. controls (3,4) and (4,4) .. (4,4.6);
 \draw (2,0) .. controls (2,1.35) and (5,1.35) .. (5,0);
 \draw (3,0) .. controls (3,.6) and (4,.6) .. (4,0);
 \draw (7,0) .. controls (7,.6) and (8,.6) .. (8,0);
 \draw (7,4.6) -- (7,3.35)
    .. controls (7,2.1) and (1,2.5) .. (1,1.25) -- (1,0);
 \draw (8,4.6) -- (8,2.15)
    .. controls (8,1.4) and (6,1.68) .. (6,.72) -- (6,0);
 \draw[refblue,densely dashed] (.55,2.3)--(8.45,2.3);
 \node[smallnum,anchor=east] at (.75,3.25) {$M$};
 \node[smallnum,anchor=east] at (.75,1.25) {$L$};
 \node at (4.5,-.92) {Closed factors $C=M L$};
\end{scope}
\begin{scope}[xshift=7.25cm,wire]
 \foreach \i in {1,...,8}{
   \draw (\i,1.13)--(\i,3.47);
   \node[smallnum,fill=white,inner sep=1pt] at (\i,3.19) {\i};}
 \draw (2,3.47) .. controls (2,4.82) and (5,4.82) .. (5,3.47);
 \draw (3,3.47) .. controls (3,4.07) and (4,4.07) .. (4,3.47);
 \draw (7,3.47) .. controls (7,4.07) and (8,4.07) .. (8,3.47);
 \draw[refblue] (1,3.47) .. controls (1,5.59) and (6,5.59) .. (6,3.47);
 \fill[refblue] (3.5,5.06) circle (2.3pt) node[above] {$x$};
 \draw (1,1.13) .. controls (1,-.99) and (6,-.99) .. (6,1.13);
 \draw (2,1.13) .. controls (2,-.22) and (5,-.22) .. (5,1.13);
 \draw (3,1.13) .. controls (3,.53) and (4,.53) .. (4,1.13);
 \draw[refblue] (7,1.13) .. controls (7,.53) and (8,.53) .. (8,1.13);
 \fill[refblue] (7.5,.68) circle (2.3pt) node[below] {$y$};
 \draw[fill=white,draw=ink] (3.58,1.69) rectangle (7.42,2.78);
 \node at (5.5,2.235) {$\scriptstyle(4\,5\,6)^4\,4\,5$};
 \node at (4.5,-.92) {Closing $L D M$};
\end{scope}
\end{tikzpicture}
\caption{The dashed line cuts two strands. In the rotated diagram
the unique matching at each end closes them. The marked upper
and lower arcs give the two distinct algebra actions.}
\label{fig:two-marks}
\end{figure}

There is exactly one pairing of two ends. Thus $H_1$ is the
algebra $K[X]/(X^2)$ with $|X|=2$ as an operator, and the
bimodule of $L D M$ is computed by closing the two upper ends
together and the two lower ends together. The closures are
marked $x$ above and $y$ below in Figure~\ref{fig:two-marks}.
They act by the two dots. The quotient is termwise
\begin{equation}\label{eq:marked-quotient}
                    x=z y .
\end{equation}
Indeed the upper arc carries the left multiplication, and
$\eta^{|X|}=z$ in the definition of $\mathcal Q_1$.
The inactive strands $3,2,1,8$ return the active strands
$4,5,6,7$, respectively. In particular the mark $x$ lies on
the return of strand $6$ and $y$ on the return of strand $7$.

\smallskip
\noindent\emph{The two marked actions.}
Number the active strands locally by $1,2,3,4$. With the
positive crossing convention $[1\to U_i]$ of Mukherjee and
Sch\"utz \cite{MS}, the diagram is the closure $L_3$ of
$(\sigma_1\sigma_2\sigma_3)^4\sigma_1\sigma_2$. Here
$\sigma_i$ is the positive crossing of strands $i,i+1$.
The first three strands are on the $T(3,4)$ component and
the fourth is on the unknot. The two marks are precisely the
closing arcs for the last two strands used in the proof of
\cite[Lemma~4.1 and (3), pp.~9--10 of the preprint]{MS}. In their order of
actions, specified in \cite[\S2]{MS}, $x$ acts first and
$y$ second.

For the next display use their quantum grading, in which
$1,X$ have degrees $1,-1$, respectively, and braces
increase the grading. Write $A=R_0\otimes_K R_0$ with
this grading. After extension to $K$,
\cite[Lemma~4.1]{MS} gives a chain homotopy equivalence
of marked bimodule complexes with the direct sum of a
complex in positions $0,\ldots,7$ and
\begin{equation}\label{eq:marked-block}
         \underset{8}{A\{24\}}\xrightarrow{\ 3x-y\ }
                            \underset{9}{A\{26\}} .
\end{equation}
To recall the coefficient, the last cancellation in that
lemma gives $2x-\frac12\Delta_{\!R}\mu_{\!R}$ on $A$,
where $\mu_{\!R}$ and $\Delta_{\!R}$ are the merging and
splitting maps. Their composite in that order is
multiplication by $x+y$. The resulting map is
$(3x-y)/2$, and $2$ is a unit in $K$.

\smallskip
\noindent\emph{Reversing the arrows and keeping both gradings.}
Our open letter has the opposite arrow. Dualize the
complex of \cite{MS} over $K$ using the Frobenius pairing
on each circle that extracts the coefficient of $X$ in
a product. It interchanges merging and splitting, while
both marked actions are self-adjoint separately. Thus the
dual resolution cube, with positions reversed, agrees with
ours up to the usual rescaling of cube signs. Explicitly
the two systems of signs have equal products around every
square, so their ratios give path-independent vertex scalars
starting at the initial vertex.

A state with $d$ turnbacks among the fourteen crossings has
position $d$ in \cite{MS} and $p=14-d$ in our cube. The
quantum degree $b_0$ of the state in \cite{MS} is its
circle degree plus $14+d$. The functional dual to that basis
vector has circle degree $b_0-14-d$ in our convention,
because the Frobenius pairing exchanges the dual basis of
$1,X$ with $X,1$ and the circle grading is reversed.
The arc bimodule contributes $1$ for the two lower ends,
and the retained turnbacks contribute $11+d$. Thus the
internal degree of this dual vector is
\[
                    j=b_0-14-d+1+11+d=b_0-2 .
\]
The same affine change of gradings applies to the homotopy
equivalence. Taking the ordinary quotient
\eqref{eq:marked-quotient} preserves a chain homotopy
equivalence because it is an additive functor.
This is the reason for using a bimodule homotopy equivalence
before the quotient.

Under these operations \eqref{eq:marked-block} becomes
a two-term complex. If $u,v$ denote the images of the free
generators on the two sides, its entire table is
\[
\begin{array}{c|ccc}
     & j=20&j=22&j=24\\ \midrule
 p=5 &0& K u &K y u\\
 p=6 &K v& K y v&0
\end{array}
\qquad
           u\longmapsto (3z-1)y v,\qquad y u\longmapsto0 .
\]
Indeed the dual free generators correspond to the functionals
on $X\otimes X$ in the two displayed copies of $A$.
All other summands have $p\ge7$. At $j=22$ the map has
rank zero precisely when $z=1/3$. It has rank one at every
$z=-q^{-1}$. Applying \eqref{eq:cut-cube} with $p=5,6$
proves the theorem.
\end{proof}

The two coefficients in Theorem~\ref{thm:counter} are
consecutive in cohomological degree and have the same weight.
Their difference between the two sides vanishes at $h=-1$,
in agreement with \cite[Proposition~3.3.27]{DMR}.
The closed letters in \eqref{eq:counter-word} are allowed in
the monoid $\underline{B}^{+}$ of
\cite[\S2.1.2, p.~752]{DMR}, the domain printed in
\cite[Conjecture~3.3.26, p.~785]{DMR}. For the corresponding preprint locations see
\cite[\S2.1.2, p.~5 and Conjecture~3.3.26, p.~44 of the
arXiv version]{DMR}. The underline is essential here. The example leaves the restriction to the
open monoid $B^+$ undecided. It is compatible with full-twist
translation \cite[Conjecture~3.3.24]{DMR} and with the duality
conjecture \cite[Conjecture~3.3.25]{DMR}.

\begin{corollary}[A split and unitary pair]\label{cor:crossed-eight}
Write $\mu=(2^4)$ and let $\Delta_8$ be the longest lift
in the eight-strand braid group. For the word
\eqref{eq:counter-word}, the multiplicity of $\mu$ in the
split $\mathrm{GL}_8$ gallery in degrees $27,28$ and weight
$22$ is one in each degree at $q=3$, and zero otherwise.
In the unitary group of dimension eight the multiplicity
of $\mu$ on $b\Delta_8$ in degrees $59,60$ and weight $42$
is zero for every $q$.
\end{corollary}
\begin{proof}
Use the permutation parabolic in $B_8$. Its branching row
for the label of Theorem~\ref{thm:counter} consists of a
single copy of $\mu$. Here $\mu^{\mathsf t}=(4,4)$,
$a_\mu=12$, $A_\mu=28-4=24$, $D_\mu=32$ and $k_\mu=20$.
Apply \eqref{eq:positive-branch} and \eqref{eq:negative-branch}.
This exhibits an exception in the comparison of
\cite[Corollary~7.2]{ZGalleries}.
\end{proof}

\section{Restriction to eight strands and the exceptional type \texorpdfstring{$E_8$}{E8}}
\label{sec:highrank}

Let $G$ be split semisimple with $w_0=-1$, of rank at least
eight, and fix a standard parabolic subgroup $S_8$ of $W$.
Number its simple reflections along the chain as in
\eqref{eq:counter-word}. For $\vartheta\in\operatorname{Irr}(W)$
write $\lambda$ for its principal series character and put
$\rho=E^{-1}(\lambda)$. We continue to normalize $P'_\rho$ with
the parameters of the ambient group.

\begin{proposition}\label{prop:two-columns}
Suppose that all constituents of $\vartheta|_{S_8}$ have at
most two columns. Let $c$ be the multiplicity of $(2^4)$ in
this restriction. For the word $b$ of \eqref{eq:counter-word}
and $i=27,28$ one has
\[
 [h^i t^{11}]P_\lambda(b)=
 \begin{cases} c & q=3,\\ 0 & q\ne 3,\end{cases}
 \qquad
 [h^i t^{11}]P'_\rho(b)=0 .
\]
\end{proposition}

\begin{proof}
\emph{Restriction of the multiplicity functor.}
The restriction of the reflection space $X^*(T)\otimes K$
to $S_8$ is its seven-dimensional reflection representation
plus a trivial space. Choose one fixed direction to complete
the former to the permutation representation. The ambient
polynomial ring then has the form $R\otimes_K S'$ with
$R=K[x_1,\ldots,x_8]$ and $S_8$ acting trivially on $S'$.
Extension $C\mapsto C\otimes_K S'$ is monoidal and takes
$B_I$ to the corresponding ambient parabolic bimodule, since
invariants under $W_I$ commute with this extension.
All its arrows are realized by the equivariant cohomology
description in Proposition~\ref{prop:two-rotations}. The
rotation calculation there uses only split Frobenius and
$w_0=-1$, and applies to every $\vartheta$. In particular
the two functors have parameters $\tau=q,-q$, respectively,
and \eqref{eq:cut-cube} holds by Theorem~\ref{thm:half-pure}.

Write $\mathscr U_{\mu,\tau}$ for the functor obtained by
tensoring horizontal maps out of the unit with the simple
Hecke module of shape $\mu$ at parameter $\tau^{-1}$.
The proof of Lemma~\ref{lem:unit-test} identifies a trace
functor with the corresponding construction from its module
at the unit. For either geometric functor this module is in
degree zero. By \eqref{eq:unit-summands} the dimension of its
$p_I/P$-summand is $\dim U(B_I)/|W_I|$, hence
$\dim\vartheta^{W_I}$ by the rational partial flag calculation
and the pure comparison. As $I$ varies, these are all the
Young subgroup tests. By deformation and the unitriangularity
in Young's rule they determine the multiplicities. Thus on
all arrows the functor is the direct sum of the
$\mathscr U_{\mu,\tau}$ with the multiplicities of
$[\mu]$ in $\vartheta|_{S_8}$, where $[\mu]$ denotes the
ordinary Specht character. The same reasoning gives ordinary
branching on restricting a type $A$ trace to fewer strands
by adjoining idle strands. Indeed the tests then use the same
parabolic projectors in the larger Hecke algebra.

\smallskip
\noindent\emph{Three disjoint pairs.}
For a product $Y=B_{i_1}\cdots B_{i_l}$ one has
\[
 \dim\mathscr U_{\mu,\tau}(Y)
       =[\mu]\bigl((1+s_{i_1})\cdots(1+s_{i_l})\bigr).
\]
In fact total dimension defines a linear functional on the
split Grothendieck ring with shifts specialized to one,
which over $K$ is $K[S_8]$. The invertible rotations make
it cyclic. On parabolic sums it agrees with $[\mu]$ by
\eqref{eq:unit-summands}. These sums determine a cyclic
functional, since irreducible characters form a basis of
such functionals and the same Young subgroup tests apply.
Commuting distant letters in the closed suffix gives the
index sequence
\[
                   3\,4\,5\,6\,2\,3\ \ 4\,7\,1\ \ 2\,3 .
\]
Put $\mu_a=(2^a,1^{8-2a})$ for $0\le a\le4$.
For $a\le2$ the product of the factors indexed by
$4,7,1$ acts by zero. It is eight times
the projector onto invariants for the Young subgroup
of type $(2,2,2,1,1)$, and $\mu_a$ does not dominate that
partition. Hence every term of these three complexes is zero.

\smallskip
\noindent\emph{Two idle strands.}
The remaining shape besides $\mu_4$ is $\mu_3$. Add two
vertical strands on the right of the eight-strand diagram,
and take the trace of shape $(2^5)$ on ten strands. Its
restriction to $S_8$ is $[\mu_4]+[\mu_3]$ by branching.
Use Proposition~\ref{prop:arc-test} on ten strands. With the
notation of Figure~\ref{fig:two-marks}, cut the two through
strands of $C$ and the two idle strands. By
\eqref{eq:cut-rotate} the new trace is
$\mathcal Q_2(M(D'\sqcup I_2))$, where $D'=LDM$ has two
upper and two lower ends and $I_2$ consists of the two
idle strands. The moving factor $L\sqcup I_2$ is fixed,
so this is a rotation of the whole cube. We retain the
same shifts for the turnbacks as before.

We describe this last trace, including its maps, as the sum of
$\mathcal Q_1(M(D'))$ and
\begin{equation}\label{eq:marked-sign}
 \mathcal S(M(D')),\qquad
 \mathcal S(V)=\operatorname{im}\bigl(
   \ker(x-y:V\longrightarrow V)
       \longrightarrow V/(x,y)V\bigr).
\end{equation}
Here $x,y$ are the two marked actions. The kernel is taken
in the graded space for the homogeneous operator $x-y$.
The map to the quotient is induced by inclusion.

Consider the two possible matchings $I_2,U_1$ on the active
strands, without circles. Write $V$ and $W'$ for the traces
with and without the idle pair, so
\[
 V(I_2)=\mathcal Q_2(H_2)=K^2,\qquad
 W'(I_2)=\mathcal Q_1(H_1)=K
\]
in degree zero. Hence all dots vanish on these spaces. On $U_1$
the two traces each give the single graded circle $R_0$. Indeed,
separating the upper pair from the lower pair cuts only the
idle strands, if present. Moving the bottom piece around by
\eqref{eq:cut-rotate} gives a circle tensored with the trace of
the idle identity, which is $K$ in degree zero in either case.
The upper dot acts on this circle by $X$ and the lower dot by
$\eta^{-2}X=z^{-1}X$ because the bottom piece moves.

In each trace write $i:I_2\to U_1$ and $j:U_1\to I_2$ for
the raw saddle maps of degree one. Neck cutting gives
\[
                 i j=(1+z^{-1})X\ne0
             \quad\text{on } R_0.
\]
It follows by grading that $j$ and $i$ have rank one and
$V(I_2)=jV(U_1)\oplus\ker i$. Identify the two copies of
$R_0$ by their circle and $jV(U_1)$ with $W'(I_2)$ by $j$.
The identity for $i j$ then identifies $i$ as well. Thus
$W'$ is one summand, while the other has value $K$ on
$I_2$, zero on $U_1$ and zero on every dot and saddle.

This splitting is valid for the whole cube. Separate the
internal circles using the basis $1,X$ of each circle factor.
This separation commutes with both boundary actions. A saddle
involving only circles uses multiplication or comultiplication.
A saddle merging a circle into an arc has entries the identity
and the arc dot, and splitting one off has these two entries
in reverse order, by the coproduct formula. A saddle reconnecting
two arcs is one of the two saddles just considered. The same
circle degrees and turnback shifts are used in both complexes.

For $I_2$ the two marked actions on the closure agree,
and \eqref{eq:marked-sign} leaves the class of $1$ in
degree zero, including the shift for the lower pair.
For $U_1$ the marked module is, up to shift,
$A=K[x,y]/(x^2,y^2)$, where the annihilator of $x-y$
is spanned by $x+y,xy$. Its image in $A/(x,y)$ is zero.
The preceding list of maps shows that \eqref{eq:marked-sign}
therefore gives exactly the complementary summand on every edge.
This proves the asserted decomposition.

The functor $\mathcal S$ is additive on marked bimodules
and preserves chain homotopy equivalences. Applied to the
dualized complex of \cite[Lemma~4.1]{MS}, it kills both
free terms of \eqref{eq:marked-block}, since the Frobenius
dual of $A$ is again free. What remains is supported in
positions $p\ge7$. On the other hand the first summand
$\mathcal Q_1(M(D'))$ is the complex for $\mu_4$ by the
original cut. Comparing dimensions in the two direct
sums proves that $\mathscr U_{\mu_3,\tau}C(b)$ contributes
nothing in positions $5,6$ in cohomology. The result now
follows from Theorem~\ref{thm:counter} and \eqref{eq:cut-cube}.
\end{proof}

\begin{corollary}\label{cor:counter-highrank}
The two coefficient formulas of Theorem~\ref{thm:counter}
hold with the same word in every split semisimple type
$B_n,C_n$ for $n\ge8$, $D_n$ for even $n\ge8$, and $E_8$,
with the following principal series labels.
In the classical types take the inflation of
$(2^4,1^{n-8})$ along $W\to S_n$. In type $E_8$ take
$\det\otimes\psi$, where $\psi$ is the unique
$50$-dimensional constituent of the permutation action
on nonzero singular classes of the root lattice modulo two.
\end{corollary}

\begin{proof}
In the classical types use the first eight permutation
coordinates. By branching all constituents have at most
two columns and $(2^4)$ occurs once, since one must remove
the bottom $n-8$ single boxes in order.

For $E_8$ we give the restriction calculation. Write
$\mathbf e=(1,\ldots,1)$ and use the lattice
\[
 \Lambda=\{b\in\mathbb Z^8:\textstyle\sum b_i\ \text{even}\}
 \ \cup\
 \{b+\tfrac12\mathbf e:b\in\mathbb Z^8,\
                         \textstyle\sum b_i\ \text{odd}\}.
\]
This is the usual $E_8$ lattice with one coordinate negated.
The only roots perpendicular to $\mathbf e$ are $e_i-e_j$,
$i\ne j$. Thus its stabilizer is a parabolic $S_8$, which
we take to be standard by choosing the chamber.
On $V=\Lambda/2\Lambda$ the quadratic form
$Q(v)=(v,v)/2\bmod 2$ has nondegenerate polar form $\beta$
by unimodularity. Let $P_0,P_1$ be the permutation modules
on the nonzero vectors of values zero and one respectively.

Write $\Pi_j$ for the permutation character on $j$-subsets
of eight letters. An integral class can be represented with
coordinate sum zero modulo four. Its subset of odd coordinates
then determines it uniquely. Indeed $2\Lambda$ consists of
the all-even vectors of sum zero modulo four and the all-odd
vectors of sum two modulo four. For a representative
$b+\tfrac12\mathbf e$ choose $\sum b_i=1\bmod4$ and use
the odd coordinates of $b$. For a subset of size $j$ the
values of $Q$ are respectively $j/2$ and $(j+3)/2$ modulo
two. Complementing subsets of size greater than four gives
\[
 P_0|_{S_8}=1+\Pi_4+\Pi_1+\Pi_3,\qquad
 P_1|_{S_8}=2\Pi_2+\Pi_1+\Pi_3.
\]
Their dimensions are $135,120$.

The $120$ opposite root pairs give all the vectors of value
one. Distinct pairs have distinct images since a nonzero
element of $2\Lambda$ has squared norm at least eight.
Thus every transvection $v\mapsto v+\beta(v,a)a$ with
$Q(a)=1$ is induced by a reflection. We check that each
permutation action has rank three and that the two characters
have inner product two. Fix $u\ne0$ and let $v,w$ be
nonzero vectors different from $u$ with
$Q(v)=Q(w)$ and $\beta(u,v)=\beta(u,w)=e$. If
$\beta(v,w)=1$ use the transvection at $v+w$. Otherwise,
for $v\ne w$, choose $t$ with
\[
 \beta(t,u)=e,\qquad \beta(t,v)=\beta(t,w)=1,\qquad Q(t)=Q(v).
\]
The linear conditions are consistent even if $u=v+w$,
when $e=0$. Their solution space has dimension at least five,
so $Q$ takes both values there. Otherwise the direction space
would be totally isotropic for $\beta$. The transvections
at $v+t,t+w$ fix $u$ and carry $v$ to $w$ in succession.
Omitting the condition on $u$ proves transitivity on each
set. Both values of $\beta(u,v)$ occur off the diagonal
for either value of $Q(v)$. Indeed each affine hyperplane
$\beta(u,v)=e$ splits into translates of a two-plane on
which $\beta$ is nondegenerate, and $Q$ takes both values
on each translate. This gives the stated orbit counts.

Consequently each permutation module has three distinct
irreducible constituents, and they share the trivial one
and exactly one other. Evaluation of quadratic forms on
root pairs embeds the symmetric square of the reflection
representation into $P_1$. Indeed the values on
$e_i\pm e_j$ determine all cross coefficients and all sums
of two diagonal coefficients. The image has dimension $36$
and contains the constants, so its trace-free part is an
irreducible of dimension $35$, and the remaining constituent
has dimension $84$. The stabilizer of the nonzero singular
class of $2e_1$ contains $W(D_8)$, whose invariant quadratic
forms are scalar multiples of the norm. Thus the $35$ does
not occur in $P_0$. The common nontrivial constituent is
the $84$ and the remaining constituent $\psi$ of $P_0$
has dimension $50$. On $S_8$ the symmetric square has
character $\Pi_1+\Pi_2$, by the squares and cross terms.
It follows that
\[
 \psi|_{S_8}=\Pi_4-\Pi_2+\Pi_1
            =[8]+[7,1]+[5,3]+[4,4].
\]
Tensoring by the determinant transposes these partitions.
Proposition~\ref{prop:two-columns} applies with $c=1$.
\end{proof}

\begin{remark}
We can identify the exceptional label by its first occurrence
in the symmetric algebra of the reflection representation.
This is in degree $56$ for $\det\otimes\psi$.
Indeed, the vectors of squared norm four in the class of $2e_1$
are precisely the $\pm 2e_i$. All coordinates of such a vector
have the same parity and eight odd coordinates are impossible.
Its class stabilizer therefore consists of signed permutations
preserving $\Lambda$, namely $W(D_8)$. By reciprocity an
occurrence of $\det\otimes P_0$ in the sense of a nonzero
homomorphism into the polynomial ring is detected by
$W(D_8)$-alternating polynomials. Each such polynomial is
divisible by every reflecting linear form of $D_8$, and
$\prod_{i<j}(x_i^2-x_j^2)$ itself is alternating of degree $56$.
For $P_1$ the stabilizer of a root pair contains the reflection
in that root and all reflections perpendicular to it. For
$e_1-e_2$ the perpendicular roots are the two signs of
$e_1+e_2$, the $60$ roots supported in positions $3,\ldots,8$,
and $64$ half-integral roots. Their $63$ hyperplanes together
with the original one force degree at least $64$ in the
alternating test. Since all constituents of $P_0$ except
$\psi$ occur in $P_1$, degree $56$ belongs to
$\det\otimes\psi$.
\end{remark}

\section{The complete multiplicity polynomials}\label{sec:full-polys}

\subsection{A second closure and the full difference}\label{subsec:opposite}

We give a criterion that detects all possible changes of rank in
the two-mark quotient. It uses the other planar closure of the
same four boundary points.

Let $T$ be a cube of two-strand tangles with the circle algebra
$K[X]/(X^2)$, dot degree two and the grading shifts that make
each saddle differential homogeneous of degree zero. In the first
closure, pair the two upper ends and the two lower ends, with
marks $x$ and $y$ on the respective closing arcs. Denote the
resulting complex by $M$ and set $Q_z=M/(x-zy)M$, term by term.
In the second closure, connect each upper end to the lower end
on the same side outside the diagram. Reduce this closure by
setting the dot on one of the two new arcs equal to zero, and
write $O$ for the resulting complex. We keep the cube positions
unchanged in both closures.

\begin{lemma}\label{lem:opposite}
Fix a cube position $p$. If either $H^p(O)=0$ or $H^{p+1}(O)=0$,
then the rank in each internal degree of
$Q_z^p\longrightarrow Q_z^{p+1}$ is constant for $z\in K$
with $z\ne 1,-1$.
\end{lemma}

\begin{proof}
Separate each internal circle using its two basis vectors $1,X$.
The two remaining matchings give the following pairs of spaces.
In the table $A=K[x,y]/(x^2,y^2)$ and $C=K[w]/(w^2)$,
with $x=y=w$ on $C$. The label $j$ is the degree of $1$ in
the first closure. Each subscript on a vector specifies its degree.
\[
\begin{array}{c|c|c}
\text{matching}&M&O\\ \midrule
\text{upper and lower pairs}& A_j&K\,1_{j+1}\\
\text{two through strands}& C_j&K\,1_{j-1}\oplus K\,X_{j+1}
\end{array}
\]
Indeed, changing the closure removes a circle in the first row
and adds one in the second row, with $1,X$ of circle degrees
$-1,1$.

We record the maps in both columns simultaneously.
The identity acts in both. The two arc dots in the first row
give $(x,0)$ and $(y,0)$, and those in the second give
$(w,0)$ and $(w,X)$, in a suitable order. The two saddles are
\[
 s=(\pi,\iota):A\longrightarrow C,\qquad
 r=(\delta,\epsilon):C\longrightarrow A,
\]
where $\pi$ substitutes $x=y=w$, $\delta(1)=x+y$,
$\delta(w)=xy$, $\iota(1)=X$, $\epsilon(1)=1$ and
$\epsilon(X)=0$. The second entries are the corresponding
maps on the last column of the table.
These formulas follow from multiplication and comultiplication.
A saddle meeting an internal circle has scalar or dot entries
after separation, so the list generates all the paired maps.
It also controls compositions. In fact
\[
 rs=(x+y,0),\qquad sr=(2w,X),
\]
and a dot on either side of a saddle gives the same dotted
saddle, with zero second entry.

Whenever a differential entry between matching copies of the same
row has nonzero scalar part, homogeneity makes this entry the same
nonzero scalar in both columns. Cancel these copies simultaneously.
For a pivot $a$ in a block matrix
$\left(\begin{smallmatrix}a&b\\ c&e\end{smallmatrix}\right)$,
the remaining block is $e-ca^{-1}b$. Thus the list of maps
continues to apply. Each cancellation splits off a contractible
pair, including after taking $Q_z$. Its contribution to the rank
depends only on the row and shift, since $A/(x-zy)A$ has basis
$1,y$ and $C/(x-zy)C$ has basis $1$ for $z\ne1$.
After finitely many steps no scalar diagonal entries remain.

Let $L_{p,j}$ and $N_{p,j}$ denote the multiplicity spaces of
$A_j$ and $C_j$ in the remaining complex at position $p$.
Write $\gamma$ and $\beta$ for the coefficients of the undotted
saddles $s$ and $r$. Write $xU+yV$ for the linear part of the
$A$-to-$A$ differential, and $wD$ for the $C$-to-$C$
differential on the first closure. Their indices are
\[
\begin{aligned}
 \gamma_{p,j}&:L_{p,j}\longrightarrow N_{p+1,j},&
 \beta_{p,j}&:N_{p,j}\longrightarrow L_{p+1,j-2},\\
 U_{p,j},V_{p,j}&:L_{p,j}\longrightarrow L_{p+1,j-2},&
 D_{p,j}&:N_{p,j}\longrightarrow N_{p+1,j-2}.
\end{aligned}
\]
On the second closure the only possible nonzero maps are
$1_C\to1_A$ with coefficient $\beta$, $1_A\to X_C$ with
coefficient $\gamma$, and $1_C\to X_C$ with some coefficient
that need not be determined. Hence $\gamma\beta=0$ by the
square of this differential. Put
\[
 B_{p,j}=\ker\gamma_{p,j}/\operatorname{im}\beta_{p-1,j+2}.
\]
If $B_{p,j}\ne0$, then $H^p(O)\ne0$. Indeed an element of
$\ker\gamma_{p,j}$ in the $1_A$ summand is a cycle, and the
$1_A$ component of every boundary belongs to
$\operatorname{im}\beta_{p-1,j+2}$.

On the first closure, the coefficients of $w$ from $A$ to $C$
and of $xy$ from $C$ to $A$ in the square of the differential
give, with the indices understood,
\[
 \gamma(U+V)+D\gamma=0,\qquad
 (U+V)\beta+\beta D=0 .
\]
Here $\pi(x)=\pi(y)=w$ and $x(x+y)=y(x+y)=xy$.
Dotted saddles and the quadratic $A$-to-$A$ entries make no
contribution to these identities, since scalar diagonal entries
have been removed. Thus $U+V$ induces
$B_{p,j}\longrightarrow B_{p+1,j-2}$.

Finally in internal degree $j$ the only possibly nonzero part of
the differential on $Q_z$ is
\[
 \begin{pmatrix}\gamma&0\\ zU+V&(1+z)\beta\end{pmatrix}
 \colon L_{p,j}\oplus N_{p,j}
 \longrightarrow N_{p+1,j}\oplus yL_{p+1,j-2}.
\]
Its rank is the sum of the ranks of $\gamma$ and $\beta$ and the
rank of the map
$\ker\gamma_{p,j}\to\operatorname{coker}\beta_{p,j}$ induced
by $zU+V$. On this last map the contribution of $U+V$ factors
through $B_{p,j}\to B_{p+1,j-2}$ and therefore vanishes under
the hypothesis. The remaining map is induced by $(z-1)U$,
whose rank is constant. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:opposite-trefoil}
For $T=LDM$ in Figure~\ref{fig:two-marks}, the second closure
satisfies $H^p(O)=0$ unless $p\in\{5,6,8\}$.
\end{lemma}

\begin{proof}
Follow the outside strands numbered $1$ and $8$ in the figure.
The new exterior arcs join top $1$ to bottom $7$ and top
$6$ to bottom $8$. Following the idle strands gives a pair at
each end of active strands $6,7$. Thus the second closure
joins the last two active strands at the top
and also at the bottom. The first two active strands retain their
ordinary returns. The braid between them is
$\Delta_4^2\sigma_1\sigma_2$, where $\Delta_4^2$ is the full
twist. The resulting knot is the positive trefoil.
Indeed represent the full twist by rotating a disc of four
points through one full turn. Slide the arc joining the last two
points down the twist by using, at every height, the rotated
copy of a short arc between these two points. The swept disc
misses the first two strands. The remaining twist on them is
$\sigma_1^2$, and the last two points are now joined immediately
above $\sigma_1\sigma_2$. The last crossing $\sigma_2$, together
with the two joining arcs and the straight fourth strand, is a
Reidemeister I curl. Removing it leaves the closure of
$\sigma_1^3$.

Orient the first three strands downwards and the fourth upwards.
The only negative crossings are the six crossings of the fourth
strand with the other three in the full twist. Reorienting
this strand changes the signs of the crossings but preserves
the underlying zero- and one-resolutions. Thus a resolution
with $d$ turnbacks has normalized Khovanov cohomological degree
$d-6=8-p$. The cube used here has the arrows reversed, as above.
Under Frobenius duality the quotient by the marked dot is dual
to its kernel. On each marked circle this kernel is the image of
the dot, and multiplication by the dot identifies the quotient
with the kernel up to internal shift. Consequently only the
ordinary reduced Khovanov cohomological support of the knot is
needed. Invariance of the marked complex and its reduction over
a field of characteristic zero follows from
\cite[\S3]{KhPatterns} by extension of scalars.

One can use the based complex in \cite[Example~3.1, (2)]{MS}.
For completeness, in the positive three-crossing diagram there
are only positions $0,1,2,3$. In position $1$ the three reduced
groups are one-dimensional. The differential from position $0$
maps onto the diagonal line in their sum, since each edge is
multiplication followed by reduction. From position $1$ to each
two-turnback state the two incident entries are the same
nonzero reduced splitting $1\mapsto 1\otimes X$ with opposite
signs, using cube signs in the crossing order. Its kernel over
all three pairs is precisely the diagonal line. Hence degree $1$
does not occur, giving the asserted support.
\end{proof}

\begin{corollary}\label{cor:full-difference}
For the label of Theorem~\ref{thm:counter} and the word
\eqref{eq:counter-word}, the entire difference is
\[
 P_\lambda(b)-P'_\rho(b)
  =\mathbf 1_{\{q=3\}}\,(h^{27}+h^{28})t^{11}.
\]
\end{corollary}

\begin{proof}
The only consecutive positions in $\{5,6,8\}$ are $5,6$.
By Lemmas~\ref{lem:opposite} and~\ref{lem:opposite-trefoil}
every differential except the one out of position $5$ has
constant rank in each internal degree on $z\ne1,-1$. The term
dimensions are constant there as well. Thus all cohomology
outside positions $5,6$ has constant dimension in each degree.
At these two positions the entire cohomology is given by
\eqref{eq:marked-block} after duality and the quotient. Only
the map in degree $22$ changes rank, and it drops by one at
$z=1/3$. Taking $z=q^{-1},-q^{-1}$ and applying
\eqref{eq:cut-cube} proves the formula.
\end{proof}

\subsection{All coefficients for the two marked actions}
\label{subsec:all-marked}

Take the closure of the positive word $(123)^4\,12$ on four strands.
At each letter use $[U_i\langle1\rangle\to 1]$ with the saddle
as differential in positions $0,1$. Keep the dot actions $x,y$ on
the third and fourth returns, respectively. Include the common internal
shift $12$ from the eleven fixed turnbacks and the lower pair.
Write
\[
 A=K[x,y]/(x^2,y^2),\qquad C=A/(x-y),\qquad |x|=|y|=2,
\]
and let a subscript denote the degree of the cyclic generator.
An entry of a matrix is the image of the corresponding generator.
In particular a scalar from $A$ to $C$ multiplies the quotient map.

In this calculation
write $d=14-p$, so that our differential decreases $d$ by one.
In addition to $Q_z$ use the additive functors
\[
 \mathcal A(V)=(xyV)\langle-4\rangle,\qquad
 \mathcal S(V)=\operatorname{im}\bigl(
    \ker(x-y:V\to V)\longrightarrow V/(x,y)V\bigr).
\]
The first retains the generator degree of each $A_j$ and kills
$C_j$. The second does the reverse, since in $A$ the annihilator
of $x-y$ is spanned by $x+y,xy$. Both kill the maps with zero scalar part
between copies of the same matching, as well as maps between
the two matchings. Consequently, after the simultaneous
cancellations of Lemma~\ref{lem:opposite}, the multiplicity
spaces $L_{p,j},N_{p,j}$ are the cohomologies of
$\mathcal A(M),\mathcal S(M)$, respectively, in bidegree $(p,j)$.

\begin{lemma}\label{lem:marked-terms}
The remaining summands of $M$ are as follows, each with
multiplicity one.
\[
\begin{array}{c|cccccccccc}
 d&0&1&2&3&4&5&6&7&8&9\\ \midrule
 A&8&&&&14&16&16&18&20&22\\
 C&&10&12&14&16&16&18&&&
\end{array}
\]
Entries give the degree of the generator.
\end{lemma}

\begin{proof}
\emph{An upper bound by resolutions.}
Cut the returns on the last two strands and retain all the
other returns on the left. On $n$ strands let $[w]_n$ denote
the resulting four-ended diagram of the positive braid $w$,
with letters numbered locally. Close the two cut returns for
the first marked complex. View the cut diagram in a disk,
with the ends of the penultimate return as the upper pair
of Section~\ref{subsec:opposite} and the ends of the last
return as the lower pair. In particular $[\,]_2$ has type $A$,
and a turnback across the two strands has type $C$.
For every subdiagram use the grading
\[
 j=12+d+\text{sum of the circle degrees}.
\]
Here $d$ counts the remaining turnbacks, with shifts for
resolved or removed crossings recorded separately.
Resolving one crossing gives an exact sequence split in each
chain degree. Thus after either additive functor the two
branches give upper bounds for cohomology dimensions, with
additivity of the graded Euler characteristic.

We simplify each branch by the tangle homotopy equivalences
of \cite[Theorem~2 and \S4]{KhTangles}, with four endpoints
fixed. These equivalences apply to the marked bimodules,
with the duality of the preceding calculation if the cube
arrows are reversed. In the unnormalized coordinates $(d,j)$,
the turnback resolution adds $(1,1)$. Removing a cancelling
pair of crossings adds $(1,1)$, and a Reidemeister III move changes neither coordinate. Removing a curl adds $(1,2)$ if the
one-resolution creates its small circle and $(0,-1)$ if the
zero-resolution does. Indeed in the former case cancellation
of the multiplication leaves the extra circle label $X$,
and in the latter cancellation of the splitting leaves $1$.
Equivalently the shifts follow by keeping the normalized
cohomological and quantum degrees fixed.

The following table gives the whole resolution tree. In each
row resolve the letter in the numbered position, counting from
one. Continue in the third column. The fourth column gives the
other branch, with its total shift for that step only.
Here $P$ denotes the three positive crossings on the first two
of three strands with the first strand returned and the third
straight.
\[
\begin{array}{c|c|c|c}
 \text{diagram}&\text{position}&\text{zero-resolution}&
                          \text{one-resolution}\\ \midrule
 {}[(123)^4 12]_4&13&[2223212332123]_4&[11]_2\ (7,8)\\
 {}[2223212332123]_4&6&[2^4\,1221122]_3\ (0,-1)&P\ (6,7)\\
 {}[2^k\,1221122]_3&1&[2^{k-1}\,1221122]_3&C\ (k+4,2k+4)\\
 {}[1221122]_3&4&[122122]_3&A\ (5,7)\\
 {}[122122]_3&4&[1^4]_2\ (0,-1)&A\ (4,5)
\end{array}
\]
Use the third row for $k=4,3,2,1$ in that order.

Here are details to check the isotopies. In the first row the
zero-resolution gives $\Delta_4^2\sigma_2$. Write
$J=123321$ for the first strand going once around the other
three. It commutes with the last three strands' braids and
$J(23)^3=\Delta_4^2$, by rotating the last three points
together during a full twist. Thus
$22232\,J\,23=\Delta_4^2\sigma_2$.
In the second row the sole remaining $1$ is a curl on the
left return. Removing it and renumbering gives
$11121122112=22221221122$. To check this equality append a
$1$ to each side. Removing the central full twist $112112$
in positions $2$ to $7$ of the first word leaves $121121$.
Removing $221221$ in positions $3$ to $8$ of the second
leaves $221221$. All four six-letter words give $\Delta_3^2$.
The last row also removes a single curl on the left return.

For the one-resolutions the following lists specify the moves
individually. Keep the original crossing numbers throughout a
row. A triple means a Reidemeister III move at the indicated
crossings, a pair removes a bigon, and a singleton removes a
curl. All the curls on these branches contribute $(1,2)$.
\[
\begin{array}{c|l}
 1&(1,14),(10,11),(8,9),(6),(3,5),(2,4)\\
 2&(5,11,7),(5,10),(7,12),(4,11,8),(4,9),(8,13),(11)\\
 3&(2),\ldots,(k),\ (k+1,k+2),(k+3,k+4),
                          (k+5,k+6),(k+7)\\
 4&(5),(1,3,2),(1),(2,6),(3,7)\\
 5&(1,3,2),(1),(2,5),(3,6)
\end{array}
\]
The first row leaves crossings $7,12$, and the second leaves
$1,2,3$. In the third row omit the initial list of curls for
$k=1$.

For $[1^m]_2$, resolving the leading crossing successively
gives $A$ at $(0,10)$ and $C$ at $(i,10+2i)$ for
$1\le i\le m$. Indeed the other $i-1$ crossings next to a
turnback are curls. For $P$ all summands are of type $A$.
The all-vertical state has an extra unmarked circle, giving
$(0,9),(0,11)$. The same curl calculation gives
$(i,9+2i)$ for $1\le i\le3$. The edge from the state with just
the last turnback splits off the unmarked circle and has
nonzero coefficient on its $X$ label, even after applying
$\mathcal A$. The target at $(0,11)$ thus has zero homology.
Its Euler characteristic with the position $(1,11)$ then
excludes that term as well.

Adding the shifts now gives exactly the displayed table in the
statement, together with four further possible $C$ terms
\[
 (d,j)=(7,20),(8,20),(8,22),(9,22).
\]
By \eqref{eq:marked-block}, $\mathcal S$ has zero cohomology
for $d\ge8$. The Euler characteristic in degree $20$ then
removes the remaining possibility $(7,20)$. In every internal
degree occurring only once in a row the Euler characteristic
forces that entry to occur. The only possible losses are the
two $A_{16}$ terms together or the two $C_{16}$ terms together.
Here the functors are used on each branch of a degreewise
split sequence, so exactness of a quotient on general modules
is not needed.

\emph{Forcing the middle terms.}
We use a homogeneous deformation of the original cube.
Over $K[T]$, with $|T|=4$, replace $X^2=0$ by $X^2=T$.
With the same counit, the coproduct on $1$ is unchanged
and that on $X$ becomes $X\otimes X+T(1\otimes1)$.
These formulas give a Frobenius algebra, as the bases
$(1,X)$ and $(X,1)$ are dual. The two types of summands
are now
\[
 \widehat A=K[T,x,y]/(x^2-T,y^2-T),\qquad
 \widehat C=\widehat A/(x-y).
\]
The same sequence of scalar cancellations on $M$ works
over $K[T]$. Indeed every pivot between summands of the
same type and shift is still the same scalar by homogeneity,
and the formula for the remaining differential commutes with
setting $T=0$. In the surviving table each possible entry
has generator degree difference at most two. It is therefore
determined by its specialization at $T=0$, since an element
divisible by $T$ has degree at least four relative to the
target generator. In particular the two saddle maps still
send $1$ to $1$ and $x+y$, respectively.

Set $T=1$ and further set $(x,y)=(1,\varepsilon)$, where
$\varepsilon=\pm1$. Each $A$ summand contributes a line,
and a $C$ summand contributes a line just when $\varepsilon=1$.
The homology of this specialization consists of one line at
$d=0$ for $\varepsilon=-1$, and one line at $d=6$ for
$\varepsilon=1$.
To see this on the original cube, colour segments between
crossings by the two idempotents $(1\pm X)/2$, with the
specified eigenvalues on the marked returns. Products of
different colours vanish and each idempotent splits into
a nonzero scalar times its tensor square. Thus for a fixed
colouring the compatible resolutions form a cube. If a
crossing has all four colours equal, its edges in this cube
are invertible and the cube is contractible. In any other
compatible colouring the colour changes along each strand
at a crossing, and the resolution is unique. Multiply each
eigenvalue by $(-1)^i$ at strand position $i$. These modified
signs follow the strands unchanged. By the closure permutation
they agree on the first three strands and are fixed by the
two marked returns. A turnback occurs exactly when the
modified signs differ. For $\varepsilon=-1$ they all agree,
and for $\varepsilon=1$ there are six turnbacks, at the
crossings of the fourth strand.

For $\varepsilon=-1$, exactness at $d=4$ forces $A_{16}$
at $d=5$, so both $A_{16}$ terms occur.
For $\varepsilon=1$, the four terms at $d=0,1,2,3$ are
lines. Exactness forces nonzero maps out of $d=1,3$ and
zero maps out of $d=2,4$. In particular $\gamma$ from
$A_{14}$ to $C_{14}$ is zero.
Now in $O$ the vector $X_C$ of $C_{14}$ at $d=3$ is a
cycle of degree $15$ and must be a boundary by
Lemma~\ref{lem:opposite-trefoil}. Its only remaining possible
source is $1_C$ of $C_{16}$ at $d=4$. This forces both
$C_{16}$ terms and proves the table.
\end{proof}

\begin{proposition}\label{prop:marked-blocks}
With suitable homogeneous generators the marked complex is
homotopy equivalent over $A$ to a direct sum of the following
two-term complexes. The source is in position $p$, the target
in position $p+1$. Each entry gives the image of the generator.
\[
\begin{array}{c|c|c|c}
 p&\text{source}&\text{target}&\text{differential}\\ \midrule
 5&A_{22}&A_{20}&(y-3x)/2\\
 7&A_{18}&A_{16}\oplus C_{18}&
    \left(\begin{smallmatrix}x-y\\2\end{smallmatrix}\right)\\
 9&A_{16}\oplus C_{16}&A_{14}\oplus C_{16}&
    \left(\begin{smallmatrix}y-x&x+y\\-1&0\end{smallmatrix}\right)\\
 11&C_{14}&C_{12}&2x\\
 13&C_{10}&A_8&-x-y
\end{array}
\]
\end{proposition}

\begin{proof}
Use the two specializations in Lemma~\ref{lem:marked-terms}.
For $\varepsilon=1$ the maps out of $d=1,3$ are nonzero.
Those out of $d=2,4$ are zero, so the next map, out of
$d=5$, is an isomorphism between two planes.
It follows that the map out of $d=6$ is zero and that out
of $d=7$ has rank one, since the homology at $d=6$ has
dimension one. Thus the map out of $d=8$ is zero.
The two off-diagonal entries at $d=5$ must be nonzero,
since a scalar entry between the two $C_{16}$ terms was
excluded. At $d=7$ the map from $A_{18}$ to $C_{18}$
also has nonzero $\gamma$. Indeed in $O$ the $1_A$ of
$A_{18}$ has no possible incoming boundary in its degree
and $O$ is exact there.

For $\varepsilon=-1$ the surviving $A$ terms form the
line at $d=0$ and three consecutive pairs in degrees
$4,5$, $6,7$ and $8,9$. The map between the two $A_{16}$
terms is zero by scalar cancellation. Exactness away from
$d=0$ forces nonzero maps within each pair and zero between
pairs. Together the two specializations detect every entry
in the original table. Indeed an $A$-to-$A$ linear form is
determined by its values at $(1,1),(1,-1)$, and every other
possible nonzero entry is a multiple of a single map which
is nonzero at $(1,1)$. This proves that the pairs are separate
two-term complexes.

At $d=5,7$ the $A$-to-$A$ entry is $ux+vy$ with
$u-v\ne0$. In the target add to the $A$ component a scalar
multiple of the map $\delta$ from the $C$ component. Since
$\gamma\ne0$, this changes the entry by any chosen multiple
of $x+y$. Thus we can make it a nonzero multiple of $x-y$.
Independent rescalings of the generators give the indicated
matrices, including the entries at $d=1,3$. The remaining
map at $d=9$ is proportional to $3x-y$ by
\eqref{eq:marked-block}. Equivalently its specialization
at $x=y/3$ is zero by that calculation, and the form is
nonzero at $x=1,y=-1$.
\end{proof}

\subsection{The two polynomials}

Define
\begin{align*}
 F_4={}&h^{22}t^4+h^{24}(t^6+t^7+t^8)+h^{25}t^7\\
       &\quad +(h^{26}+h^{27})(t^9+t^{10})+h^{29}t^{12},\\
 F_3={}&h^{23}t^5+h^{24}t^6+h^{25}(t^7+t^8)+h^{26}(t^8+t^9).
\end{align*}

\begin{theorem}\label{thm:complete-table}
In the situation of Proposition~\ref{prop:two-columns} let $c,d$
be the multiplicities of $[2^4]$ and $[2^3,1^2]$,
respectively, in $\vartheta|_{S_8}$. For the mixed word $b$
of \eqref{eq:counter-word} one has
\[
 P'_\rho(b)=cF_4+dF_3,\qquad
 P_\lambda(b)=cF_4+dF_3+c\,\mathbf 1_{\{q=3\}}
                         (h^{27}+h^{28})t^{11}.
\]
For the labels of Corollary~\ref{cor:counter-highrank},
$(c,d)=(1,n-8)$ in classical types and $(c,d)=(1,1)$ in type $E_8$.
\end{theorem}

\begin{proof}
In the proof of Proposition~\ref{prop:two-columns} the three
shapes with fewer than three rows of length two give zero on
every term. The $\mu_4$ complex is the quotient by $x-zy$.
The extra summand for $\mu_3$ is the functor $\mathcal S$
of \eqref{eq:marked-sign}, in the sense that adding the
$\mu_4$ complex on either side gives isomorphic complexes.
Thus the $\mu_3$ cohomology dimensions are those of
$\mathcal S$ in every bidegree. Both operations are additive
and carry homotopies to homotopies. We may apply them to
Proposition~\ref{prop:marked-blocks}.

For $z\ne\pm1$ the quotient retains $1,y$ on $A$, of
degrees $0,2$ above the generator shift, and only $1$ on $C$.
The second operation kills $A$ and retains $1$ on $C$.
Here are the surviving internal degrees in each two-term
complex for $3z\ne1$. A dash denotes a zero space.
\[
\begin{array}{c|cc|cc}
\toprule
 &\multicolumn{2}{c|}{\mu_4}&\multicolumn{2}{c}{\mu_3}\\
 p&H^p&H^{p+1}&H^p&H^{p+1}\\ \midrule
 5 &24&20&-&-\\
 7 &20&16,18&-&18\\
 9 &18&14&16&16\\
 11&14&12&14&12\\
 13&-&8&10&-\\
\bottomrule
\end{array}
\]
Indeed the first arrow on the quotient has coefficient
$(1-3z)/2$ in degree $22$. The second has one nonzero
column with entry $2$ on the $C$ row. The third has matrix
$\left(\begin{smallmatrix}1-z&1+z\\-1&0\end{smallmatrix}\right)$
in degree $16$, of determinant $1+z$. The fourth vanishes,
and the last has coefficient $-1-z$. All differentials
on the second operation vanish. At $3z=1$ one adds a copy
of degree $22$ in both positions $5$ and $6$ of the first
row. Multiplication by $h^{p+j}t^{j/2}$ for an entry $j$
in position $p$ now gives the formulas, since the two
parameters are $q^{-1},-q^{-1}$. In particular the difference
also follows from Corollary~\ref{cor:full-difference}
and the independence of $\mathcal S$ from $z$.

For $n=8$ the classical label has no copy of $\mu_3$.
For $n\ge9$ its skew diagram over $\mu_3$ consists of the
box in row four, column two and a string of $n-9$ boxes
in column one. The isolated box may be removed at any of
the $n-8$ stages, the other removals being forced.
The value of $c$ and the exceptional restriction were
proved in Corollary~\ref{cor:counter-highrank}.
\end{proof}

\begin{example}
In types $B_9,C_9$ and $E_8$ the two polynomials are the same
across these three groups for the indicated labels. At $q=3$
they are $F_4+F_3$ on the normalized side and
$F_4+F_3+(h^{27}+h^{28})t^{11}$ on the other side. At $q=9$
both are $F_4+F_3$. Thus the exception distinguishes field
sizes even within one characteristic. The alternating
polynomials of the two shapes are
$F_4(-1,t)=t^4+t^6+t^8-t^{12}$ and
$F_3(-1,t)=-t^5+t^6-t^7+t^9$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:half-pure} and the gallery normalization
following it prove \textup{(i)}. Theorem~\ref{thm:relative-half}
proves \textup{(ii)}. Theorem~\ref{thm:complete-table} with
$c=1$ gives \textup{(iii)}.
Corollaries~\ref{cor:runs} and~\ref{cor:least-exceptions}
prove \textup{(iv)}.
\end{proof}

\appendix
\section{The marked reduction over \texorpdfstring{$\mathbb Z[1/2]$}{Z[1/2]}}
\label{subsec:five-blocks}

We give a second derivation of the matrices of
Proposition~\ref{prop:marked-blocks}. It uses only the
Frobenius circle algebra and scalar cancellations. In
particular it determines the coefficient $3$ in the first
map directly. Throughout this appendix the base ring is
$R_*=\mathbb Z[1/2]$. Form $A$ and $C$ of
Section~\ref{subsec:all-marked} over this ring.

\begin{proposition}\label{lem:five-blocks}
The marked saddle complex of the closure of $(123)^4\,12$
with the two returns and the shifts of
Section~\ref{subsec:all-marked} is homotopy equivalent over
$R_*[x,y]/(x^2,y^2)$ to the five two-term complexes of
Proposition~\ref{prop:marked-blocks}.
\end{proposition}

\begin{proof}
We use local circle splitting and cancellation as in
\cite[\S4]{BNFast}. Keeping the two marked returns open until the
last step makes every cancellation compatible with both actions.

\smallskip
\noindent\emph{Boundary maps.}
At an intermediate stage a summand is a matching $a$ of the exposed
ends, in position $p$ with shift $s$ before the common shift.
Colour the top ends at a crossing by the parities of their strand
positions, and the bottom ends by the opposite parities. Both
resolutions and all joining edges connect unlike colours.
For matchings $a,b$ on the same ends, superimpose them to get
alternating circles, keeping common pairs as double edges.
We represent the maps $a\to b$ used below by linear combinations of disks
bounded by these circles, with at most one dot per disk.
We write a monomial for the dots, indexing each variable by the
least end of its circle. The constant $1$ means the identity when
$a=b$ and the elementary saddle when precisely two pairs change.
With $2m$ ends and $r$ circles a monomial of $d$ dots has degree
$m-r+2d$ before shifts.

Here is the multiplication rule, including the case of more than
one saddle. For $a\to b\to c$, work on each connected component
of $a\cup b\cup c$ separately. Let $2n$ count its vertices, $k$ the
total number of circles of $a\cup b$ and $b\cup c$ in it, and $l$
the number of circles of $a\cup c$. For $d$ input dots put
\[
 g=(2+n-k-l)/2,\qquad
 \text{output}=\Delta^{(l-1)}\bigl(2^g X^{d+g}\bigr).
 \tag{*}\label{eq:boundary-product}
\]
Here $\Delta^{(0)}$ is the identity, $\Delta^{(l-1)}$ has $l$ outputs,
and $X^2=0$. Indeed the $k$ disks are glued along $n$ arcs of $b$.
Opposite boundary orientations along the glued arcs are obtained by
orienting each alternating circle from the first colour to the second
on its first matching and in reverse on its second. Thus the resulting
connected surface is orientable, has Euler characteristic $k-n$ and
has $l$ boundary circles. Neck cutting reduces each handle to $2X$
and separates the remaining boundaries by the coproduct. This also
proves that the rule is independent of the order of gluing. Explicitly
$\Delta^{(l-1)}(1)$ sums the $l$ ways of dotting all but one output,
and $\Delta^{(l-1)}(X)$ dots all outputs. These identities are
identities of the circle functor after any further gluing, which
suffices throughout.

If a pair $u,v$ of ends is joined, remove them and pair their old
partners in each matching. When they were already paired, remove
that pair and replace its circle by the two basis elements $1,X$,
in that order, with shifts $-1,+1$. On maps, attach one band at
$u,v$ in the superposition. Two distinct circles merge by
multiplication and one circle splits by $\Delta$. Count any circles
just removed from the source or target among the outputs of this
band. For a removed source circle in basis element $X^e$ take the
coefficient of $X^{1-e}$, and for a removed target circle in basis
element $X^f$ take the coefficient of $X^f$. Indeed the first
operation pairs against $X^e$ under the Frobenius trace and the
second reads the indicated coordinate. This gives the full map
between the resulting direct sums.

For a scalar entry $\alpha\ne0$ from summand $i$ to summand $t$
with the same matching and shift, delete $i,t$ and replace the
remaining entries by
\[
 D_{vu}\ \longleftarrow\
 D_{vu}-D_{vi}\alpha^{-1}D_{tu}.
 \tag{**}\label{eq:local-schur}
\]
Here targets index rows, and a missing entry is zero. Elementary row
and column operations isolate $\alpha$. The identities $D^2=0$
force the two adjacent components at this isolated pair to vanish,
so removing it gives a homotopy equivalence. Further tensor products
and gluings preserve this equivalence.

\smallskip
\noindent\emph{Choice of braid and order.}
We use the word
\[
             3321\,2323232\,122.
\]
From $(123)^4\,12$, apply the braid or commutation relation starting
at the following successive positions, counted from $1$.
A superscript is the length of the substring to be replaced.
\[
 6^2,\ 9^2,\ 4^3,\ 2^3,\ 1^2,\ 10^3,\ 8^3,\ 10^2,\
 7^2,\ 5^3,\ 11^3,\ 3^3,\ 2^2,\ 5^2,\ 3^3 .
\]
These changes preserve the complex relative to the endpoints.
For clarity, the length-three relation follows by writing
$a=U_i,\ b=U_{i+1}$ and using $aba=a$.
In position one the resolution with the middle letter deleted
gives $a$ with a circle. Its $X$ component receives the identity
from $aba$ and cancels. Its $1$ component maps by $(1,-1)$ to the
two copies of $a$ in position two, identifying those copies on
cancellation. The remaining complex, with shifts suppressed, is
\[
 (ba,ab)\longrightarrow(a,b)\longrightarrow 1
 \quad\text{in positions }1,2,3 .
\]
The first map has columns of negative and positive saddles,
respectively, and the second has signs $(+,-)$. The shifts in
these positions are $2,1,0$. Exchanging $a,b$ and reordering
the summands negates both differentials, which is absorbed by
negating position two. Both cancellations used only scalar units
$\pm1$. Commuting disjoint letters interchanges tensor factors
with the cochain sign. Thus all braid changes are integral.

Number the corners of crossing $n$ by $4(n-1)+(0,1,2,3)$ in
top-left, top-right, bottom-left, bottom-right order. Join successive
corners on each vertical strand, including the returns of strands
$1,2$ from bottom to top. Leave $(0,55)$ and $(1,39)$ open for
$x,y$. Start with the empty matching in $(p,s)=(0,0)$. For each
crossing in the table below perform the following operations.
\begin{enumerate}
\item Replace each old summand, in order, by its two extensions
$H=(01)(23)$ and $V=(02)(13)$ in local corner numbers. Their
increments in $(p,s)$ are $(0,1)$ and $(1,0)$. Copy each old
entry on both extensions and add $(-1)^p$ times the saddle
$H\to V$ for each old summand. This is the tensor differential.
Reordering the crossings multiplies a vertex by the sign of the
induced permutation of its $V$ letters.
\item Join all edges having one old and one new end, in lexicographic
order of the ordered pairs (bottom corner, top corner). Each circle
splitting replaces a summand in place by its two summands.
\item Number the resulting list from $0$ and perform the indicated
cancellations from left to right without renumbering. For the next
step sort the survivors by $(p,s,a,i)$ in increasing order, with
$i$ the old list number and $a$ the lexicographically sorted list
of pairs, smaller end first in each pair.
\end{enumerate}
The table gives the crossing $n$, the numbers $N,E$ of summands
and nonzero entries before cancellation, and the number $R$ of
survivors. Each \texttt{ii.tt} gives source $i$ and target $t$ in
\eqref{eq:local-schur}. The sign is that of the entry, positive
when omitted, and a star specifies absolute value two instead of one.
\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrl@{}}
$n$&$N$&$E$&$R$&\textnormal{Successive pivots}\\ \hline
 5 & 2 & 1 & 2 & \texttt{}\\
 6 & 4 & 4 & 4 & \texttt{}\\
 7 & 9 & 15 & 5 & \texttt{00.03 -02.04}\\
 8 & 12 & 23 & 6 & \texttt{-00.02 07.09 -03.08}\\
 9 & 14 & 29 & 8 & \texttt{07.12 02.08 -04.10}\\
10 & 19 & 44 & 9 & \texttt{-00.03 -14.17 07.12 02.04 -10.15}\\
11 & 22 & 52 & 10 & \texttt{00.02 15.20 10.16 -12.18 -07.09 03.08}\\
 4 & 20 & 42 & 20 & \texttt{}\\
12 & 53 & 153 & 23 & \texttt{01.09 -03.16 -06.19 11.26 13.29 -21.37 20.33 30.42 -41.43}\\
   & & & & \texttt{32.34 -47.49 50.52 -23.40 31.46 04.10}\\
 3 & 56 & 163 & 22 & \texttt{00.05 04.10 -02.13 17.27 49.54 41.52 09.11 -39.47 -46.48}\\
   & & & & \texttt{-12.20 -19.21 22.32 -34.42 -24.35 31.33 -44.50 -26.28}\\
13 & 53 & 163 & 21 & \texttt{02.09 46.51 41.47 -43.49 04.17 -06.14 19.31 -28.39 -38.40}\\
   & & & & \texttt{-16.24 23.33 26.36 -13.15 35.44 08.10 30.32}\\
14 & 59 & 172 & 19 & \texttt{08.10 -00.02 05.07 -04.21 -16.18 50.56 52.58 45.51 -47.53}\\
   & & & & \texttt{46.55 42.48 11.23 -22.32 31.40 34.43 -13.15 12.27 -20.30}\\
   & & & & \texttt{-37.39 35.41}\\
 2 & 50 & 108 & 16 & \texttt{-00.05 -02.13 04.10 29.37 31.33 -36.40 39.43 42.46 -45.48}\\
   & & & & \texttt{-09.11 23.34 26.32 -15.27 17.19 07.21 -12.14 20.22}\\
 1 & 41 & 76 & 13 & \texttt{-00.05 -12.21 20.22 23.28 -27.31 30.34 33.37 -36.39 17.25}\\
   & & & & \texttt{-14.18 -04.06 07.15* 02.10* 09.11}\\
\end{tabular}
\end{center}

For example, at $n=7$ the joins are $(18,24)$ and $(22,25)$.
In the resulting nine summands, numbers $0,2,3,4,7$ have matching
$(16,17)(21,23)(26,27)$. The entries $D_{30}=1$ and $D_{42}=-1$
cancel in turn. The second changes $D_{71}$ from zero to
$0-1(-1)^{-1}1=1$. As an intermediate matrix, after $n=11$ the
six ends are $(16,17,21,39,42,43)$. Renumber them temporarily from
$1$ to $6$ in that order and set
\[
\begin{array}{lll}
 a=(12)(34)(56),& b=(15)(23)(46),& c=(12)(35)(46),\\
 d=(14)(23)(56),& e=(15)(26)(34).
\end{array}
\]
Writing $X_i$ for the dot indexed by $i$, the successive lists in
positions $2,\ldots,7$, with shifts as subscripts, are
\[
 a_7,\quad(a_5,b_5),\quad(c_4,d_4),\quad(c_2,d_2),
       \quad(a_1,b_1),\quad e_0 .
\]
The five matrices in order are
\begingroup\small
\setlength{\arraycolsep}{3pt}
\[
 \binom{X_1+X_5}{1},\quad
 \begin{pmatrix}-1&1\\-1&1\end{pmatrix},\quad
 \begin{pmatrix}-X_1-X_4&1\\-1&X_2+X_5\end{pmatrix},\quad
 \begin{pmatrix}1&-1\\1&-1\end{pmatrix},\quad
 \begin{pmatrix}1&-1\end{pmatrix}.
\]
\endgroup

\smallskip
\noindent\emph{The last four ends.}
Write $P=(0,55)(1,39)$ and $Q=(0,1)(39,55)$.
For the last starred pivot the submatrix with columns $1,2$ and
rows $3,10$ just before cancellation is
\[
 \begin{pmatrix}X_0-X_1&-1\\1&2\end{pmatrix}.
\]
The two off-diagonal maps are signed saddles between $P$ and $Q$.
Their unsigned composite on $P$ is $X_0+X_1$ by
\eqref{eq:boundary-product}. Thus the retained entry is
$X_0-X_1+(X_0+X_1)/2$.

For completeness, the entire list after the last row, in positions
$5,\ldots,14$, is
\[
 P_{12},\ P_{10},\ P_8,\ (P_6,Q_7),\ (Q_5,P_6),\
 (P_4,Q_5),\ Q_3,\ Q_1,\ Q_{-1},\ P_{-2}.
\]
Let $u=X_0,\ v=X_{39}$ on $Q$. The consecutive matrices are
\[
\begin{gathered}
 (3X_0-X_1)/2,\quad 0,\quad
 \binom{X_0-X_1}{2},\quad
 \begin{pmatrix}0&v-u\\0&0\end{pmatrix},\quad
 \begin{pmatrix}1&-2X_0\\0&1\end{pmatrix},\\
 \begin{pmatrix}0&v-u\end{pmatrix},\qquad
 u+v,\qquad u-v,\qquad -1 .
\end{gathered}
\]
Closing by $P$ sends $P_s$ to $A_{s+10}$ and $Q_s$ to $C_{s+11}$,
since the common shift is $12$ and each circle contributes $-1$
on its generator. On $P$ the dots are $x,y$. On $Q$ one has
$u=v=x$. A saddle $P\to Q$ is the quotient $\pi$, and a saddle
$Q\to P$ sends $1$ to $x+y$. In particular all the displayed
differences $v-u$ and $u-v$ vanish. In position nine put the
$A$ column first and add the $C$ column precomposed with $\pi$
to it. Negate the $C$ row in position ten and the generator in
position five. This gives exactly the five asserted maps.
The circle pairing is unimodular over $\mathbb Z$, and the last
column operation is an integral shear. The only divisions in the
entire reduction are by the pivot values $\pm1$ and $2$.
This proves the assertion over $\mathbb Z[1/2]$ as well.
\end{proof}

\end{document}